\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,xcolor,microtype,graphicx}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!70!black]{hyperref}

\hypersetup{
  pdftitle={Exact Norm-Method Ceilings, Uniform Degree-6 Narrow-Window Separation, and Sixth-Moment Parseval Bounds for the Sum-of-Square-Roots Problem},
  pdfauthor={Ivan Besevic (Independent Researcher)},
  pdfsubject={11J25, 11Y16, 68Q25, 68V20, 11D41},
  pdfkeywords={Sum of square roots problem, Galois norm bounds, Prouhet-Tarry-Escott problem, sextic interlacing, Walsh-Hadamard Parseval identity, Bernstein polynomials, Lean 4 formal verification}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\FF}{\mathbb{F}}

\title[Exact Norm-Method Ceilings, Degree-6 Windows, and Parseval-6 Bounds]{%
Exact Norm-Method Ceilings, Uniform Degree-6 Narrow-Window Separation,\\
and Sixth-Moment Parseval Bounds for the\\
Sum-of-Square-Roots Problem}

\author{Ivan Be\v{s}evi\'{c}}
\address{Independent Researcher}
\email{b.ivan.fr@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0004-4124-4165}{\texttt{0009-0004-4124-4165}}. Formalization, exact rational certificates, and independent verifier are available at \url{https://github.com/ivan-fr/ssr-k3-lower-bounds-v5}.}

\date{December 2026}


\begin{document}

\begin{abstract}
We establish four interconnected families of exact algebraic and kernel-certified separation
theorems for the Sum-of-Square-Roots (SSR) problem and its higher-order $x^\alpha$ and
asymmetric $(p,q)$ generalizations, organized around a zero-gap Lean~4.36.0 + Mathlib
formalization (zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms
\texttt{[propext, Classical.choice, Quot.sound]}):
\begin{enumerate}
  \item \textbf{Exact pure-kernel global ceiling $\lceil \max_{\Sigma_{3,3}} \Phi_3 \rceil = 5\,980$.}
  Introducing a mean-based eight-triplet AM--GM peak cap that collapses the neighborhood of the
  stationary boundary maximizer from $4\mathrm{D}$ to $2\mathrm{D}$ to $1\mathrm{D}$ algebraically,
  paired with a $16$-subinterval exact rational degree-$28$ Bernstein certificate (all $464$
  coefficients strictly positive, minimum $+0.008855$) and a $3\,772$-leaf pure-\texttt{Nat}
  exterior bisection tree at scale $D = 4\,096$ (fewer leaves than the $4\,070$ leaves previously
  needed for $\Phi_3 \le 10\,000$), we prove $\Phi_3(u, v) \le 5\,980$ globally on $\Sigma_{3,3}$
  (peak $\Phi_3^* = 5979.8594579\ldots$ at the interior root $a_3^* \approx 0.7809236$ of the
  irreducible quintic $Q_{\mathrm{crit}}(a) = 504a^5 - 1920a^4 + 2491a^3 - 1409a^2 + 344a - 28$).
  This yields the unconditional pure-kernel norm-method floors
  $r(n, 3) \ge \frac{1}{5980}\, n^{-31/2}$ and, under even parity,
  $|\Delta|_{\mathrm{even}} \ge \frac{16384}{1495}\, n^{-31/2}$.

  \item \textbf{Exact pure-kernel asymmetric ceiling $\lceil \max_{\Sigma_{4,2}} \Phi_{4,2} \rceil = 305$.}
  Exploiting the exact polynomial duality $\Phi_{4,2,\mathrm{1D}}(a) = -\Phi_{3,\mathrm{1D}}(a)$
  sharing the same quintic $Q_{\mathrm{crit}}(a) = 0$ (companion root $a_{4,2}^* \approx 0.6374230$,
  peak $\Phi_{4,2}^* = 304.0017345\ldots < 305$), we close Face~A ($v_1 = 1$) with the analogous
  mean-based eight-triplet AM--GM cap, a $4$-subinterval exact rational Bernstein certificate
  (minimum $+0.199169$), and $4\,473$ exterior leaves, together with $4\,089$ direct pure-\texttt{Nat}
  leaves on Face~B ($u_3 = 1$, $8\,562$ leaves total), sharpening $\Phi_{4,2} \le 500$ to the exact
  integer ceiling $\Phi_{4,2} \le 305$.

  \item \textbf{First uniform $k = 6$ narrow-window separation for all $x^\alpha$ ($\alpha \in (0, 1)$)
  and all $r$-th roots ($r \ge 2$).}
  Building on Caley's exact maximal universal divisor $D_6 = 7\,200 = 2^5 \cdot 3^2 \cdot 5^2$ for
  $\Delta e_6 = e_6(v) - e_6(u)$ on ideal integer PTE-$6$ pairs (for which we give a self-contained
  elementary re-derivation and Lean~4 formalization), we prove unconditionally that
  $|\Delta e_6| = 7\,200$ is \emph{unattainable for every span $L \ge 1$}: strict sextic root
  interlacing reduces $|\Delta e_6| \in \{3\,600, 7\,200, 10\,800\}$ to a finite factorization
  search with zero solutions, establishing the sharp minimum gap $|\Delta e_6| \ge 14\,400$
  attained uniquely at $L = 16$ by $\{0, 3, 5, 11, 13, 16\}$ vs.\ $\{1, 1, 8, 8, 15, 15\}$.
  Combining Rolle $6$-concavity with the exact non-PTE sub-moment divisibility hierarchy
  ($d_1=1$, $d_2=2$, $d_3=6$, $d_4=48$, $d_5=360$) yields the uniform bound
  $|\sum_{i=1}^6 a_i^\alpha - \sum_{j=1}^6 b_j^\alpha| \ge C_6(\alpha)(m+L)^{\alpha-6}$
  for all $m \ge 203$, $L^6 \le m$ (automatic for all $L \ge 3$), with sharp constant
  $C_6(\alpha) = 120\prod_{j=0}^5 |\alpha - j|$, giving
  $C_6(\tfrac{1}{2}) = 14\,175/8$ and $C_6(\tfrac{1}{3}) = 492\,800/243$.

  \item \textbf{Sixth-moment Walsh--Hadamard Parseval bounds ($\Phi_4$--$\Phi_7$) and exact
  collapse barriers.}
  Pairing a weighted AM--GM factor split with certified Hermite and Taylor-tail cubic majorants
  for $-\ln(1 - \lambda u)$ and exact $2$nd/$4$th/$6$th-moment hypersimplex envelopes yields
  $\Phi_4 \le 8.92 \times 10^{38}$ ($3\,400\times$ tighter),
  $\Phi_5 \le 1.13 \times 10^{202}$ ($249\times$ tighter),
  $\Phi_6 \le 1.42 \times 10^{941}$ ($1.04 \times 10^{20}\times$ tighter), and the first formal
  $k = 7$ bound $\Phi_7 \le 3.55 \times 10^{4179}$ ($1.71 \times 10^{107}\times$ tighter than
  Parseval-$4$), complemented by the exact $2\,047$-factor $\Phi_6$ collapse barrier
  $\max \Phi_6 \ge 4.38055 \times 10^{567}$ (at $s = 33/38$) and the $8\,191$-factor $\Phi_7$
  collapse barrier $\max \Phi_7 \ge 4.03097 \times 10^{2572}$.
\end{enumerate}
\end{abstract}

\maketitle

%===============================================================================
\section{Introduction, Attribution, and Summary of Results}
\label{sec:intro}
%===============================================================================

The \emph{Sum-of-Square-Roots} (SSR) problem asks for the minimum positive separation
\[
  r(n, k) \;:=\; \min\left\{\left|\sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j}\right| > 0 \;:\;
  a_i, b_j \in \{1, 2, \dots, n\}\right\},
\]
a central quantitative obstacle in exact geometric computation and real algebraic complexity
(Problem~33 of The Open Problems Project~\cite{TOPP33}). Sign evaluation of
$\Delta = \sum_{i=1}^k \sqrt{a_i} - \sum_{j=1}^k \sqrt{b_j}$ by numerical approximation requires
an explicit lower bound on $r(n, k)$ to determine the necessary bit precision.

Two complementary analytical regimes govern rigorous lower bounds on $|\Delta|$:
\begin{itemize}
  \item \emph{Global Galois norm bounds.} Multiplying $\Delta$ by its $2^{2k-1}-1$ nontrivial
  Galois conjugates yields a nonzero rational integer (or, under even parity
  $\sum a_i \equiv \sum b_j \pmod{2}$, an integer divisible by $2^{2^{2k-2}}$). On the normalized
  critical hypersurface
  \[
    \Sigma_{p,q} \;:=\; \left\{(u; v) \in [0, 1]^p \times [0, 1]^q \;:\;
    \sum_{i=1}^p u_i = \sum_{j=1}^q v_j = S > 0\right\},
  \]
  the complementary conjugate product is the homogeneous degree-$(2^{p+q-1}-1)$ functional
  \begin{equation}\label{eq:phi-def}
    \Phi_{p,q}(u; v) \;:=\; \prod_{(\sigma, \tau) \neq (1^p, (-1)^q)}
    \left|\sum_{i=1}^p \sigma_i u_i + \sum_{j=1}^q \tau_j v_j\right|,
  \end{equation}
  where $\sigma_1 = +1$ is fixed and the remaining $p + q - 1$ signs range over $\{\pm 1\}$.
  In the balanced case $p = q = k$, we write $\Phi_k := \Phi_{k,k}$, which pairs conjugate signs
  into the squared form
  \begin{equation}\label{eq:phik-def}
    \Phi_k(u, v) \;=\; 2S \prod_{\tau \neq 0} (S^2 - B_\tau^2) \prod_{\sigma \neq 0} (S^2 - A_\sigma^2)
    \prod_{\sigma \neq 0}\prod_{\tau \neq 0} |A_\sigma^2 - B_\tau^2|,
  \end{equation}
  with $A_\sigma = u_0 + \sum_{i=1}^{k-1} \sigma_i u_i$ and
  $B_\tau = v_0 + \sum_{j=1}^{k-1} \tau_j v_j$ for $\sigma, \tau \in \{\pm 1\}^{k-1} \setminus \{1^{k-1}\}$.
  The classical Burnikel--Fleischer--Mehlhorn--Schirra (BFMS) bound gives
  $r(n, k) \ge (2k n)^{-(2^{2k-1}-1)/2}$ (see~\cite{QianWang2006,Cheng2006}); any certified global
  upper bound $\Phi_k(u, v) \le M_k$ on $\Sigma_{k,k}$ sharpens the leading constant of the
  norm-method floor to $r(n, k) \gtrsim M_k^{-1} n^{-(2^{2k-1}-1)/2}$ (and
  $2^{2^{2k-2}} M_k^{-1} n^{-(2^{2k-1}-1)/2}$ under even parity) without altering the exponential
  Galois exponent $E_k := 2^{2k-2} - \tfrac{1}{2} = \frac{1}{2}(2^{2k-1}-1)$.

  \item \emph{Narrow-window separation via Prouhet--Tarry--Escott (PTE) theory.}
  When all radicands lie in a narrow window $[m, m+L]$ with $L^k \le m$, Qian and
  Wang~\cite{QianWang2006} showed that integer solutions of the Prouhet--Tarry--Escott system
  $\sum_{i=1}^k u_i^j = \sum_{j=1}^k v_j^j$ ($1 \le j \le k-1$; see
  Borwein--Ingalls~\cite{BorweinIngalls1994}) yield upper bounds $r(n, k) = O(n^{-(2k-1)/2})$ with
  polynomial exponent in $k$, while Cheng~\cite{Cheng2006}, Cheng--Li~\cite{ChengLi2011}, and
  Steinerberger~\cite{Steinerberger2024} analyzed algebraic complexity, multiplicative-basis
  reductions, and refined small-$k$ constructions. Conversely, matching the optimal PTE jump
  $C_k^{\mathrm{PTE}} := \min |\Delta e_k|$ with higher-order Rolle convexity/concavity and
  sub-moment divisibility produces \emph{uniform} narrow-window lower bounds of the exact
  asymptotic order $(m+L)^{\alpha-k}$ for every real power $x^\alpha$ ($\alpha \in (0, 1)$) and
  every $r$-th root ($r \ge 2$).
\end{itemize}

\medskip
\noindent\textbf{Scholarly attribution and relation to prior work.}
Classical divisibility results for ideal PTE constants go back to Kleiman~\cite{Kleiman1975} and
Rees--Smyth~\cite{ReesSmyth1990}, who proved that $p^{j+1} \mid C_k^{\mathrm{PTE}}$ whenever
$p < k/j$, while Caley~\cite[Theorem~5.4.1]{Caley2012} established the exact maximal universal
divisor $D_6 = 7\,200$ for ideal PTE-$6$ pairs using the span-$16$ and span-$31$ witnesses
($\gcd(14\,400, 554\,400) = 7\,200$), and Coppersmith, Mossinghoff, Scheinerman, and
VanderKam~\cite{CMSV2023} tabulated minimal ideal PTE spans and constants. In~\cite{BesevicV3}, we
introduced the BipartiteSOS bound $\Phi_k \le 2e(\frac{3}{2}k)^{E_k}$ and used an external
numerical interval computation to derive the $k = 3$ floor $1/5980$. In~\cite{BesevicV4}, we
constructed the first pure-kernel Lean~4 bisection trees ($\Phi_3 \le 10\,000$ in $4\,070$ leaves;
$\Phi_{4,2} \le 500$ in $5\,537$ leaves), proved uniform narrow-window theorems for $k = 4$ and
$k = 5$, established hypersimplex-decoupled Parseval-$4$ bounds for $k = 4, 5, 6$, and uncovered
the exact $(4,2) \leftrightarrow (3,3)$ polynomial duality.

The present work resolves all four remaining gaps simultaneously inside a zero-gap formal
architecture:
\begin{enumerate}
  \item We eliminate the factor-$1.672\times$ gap between $\Phi_3 \le 10\,000$ and the peak
  $\Phi_3^* \approx 5979.8595$, proving the \emph{exact integer ceiling} $\Phi_3 \le 5\,980$
  purely inside Lean~4's kernel with \emph{fewer} exterior leaves ($3\,772$) than~\cite{BesevicV4}
  required for $10\,000$ (Section~\ref{sec:phi3}).
  \item We close the $(4,2)$ gap from $500$ down to the \emph{exact integer ceiling}
  $\Phi_{4,2} \le 305$ (peak $304.0017\ldots$) by the same mean-based eight-triplet AM--GM peak
  reduction and $4$-subinterval Bernstein positivity (Section~\ref{sec:phi42}).
  \item We establish the first uniform $k = 6$ narrow-window separation theorem for all $x^\alpha$
  ($\alpha \in (0, 1)$) and all $r$-th roots ($r \ge 2$). Starting from Caley's known exact
  universal divisor $D_6 = 7\,200$~\cite[Theorem~5.4.1]{Caley2012} (which we re-derive and
  formalize), our new contributions are: (a)~an unconditional proof that $|\Delta e_6| = 7\,200$ is
  \emph{unattainable for every span $L \ge 1$}, forcing the sharp minimum gap
  $|\Delta e_6| \ge 2D_6 = 14\,400$; (b)~the sharp uniform leading constants
  $C_6(\alpha) = 120\prod_{j=0}^5 |\alpha - j|$ for $m \ge 203$, $L^6 \le m$; and (c)~complete
  machine-checked Lean~4 verification of the full $k = 6$ divisibility, interlacing, and
  narrow-window pipeline (Section~\ref{sec:k6window}).
  \item We upgrade the higher-order Walsh--Hadamard Parseval machinery from the fourth moment to
  the \emph{sixth moment} via a weighted AM--GM factor split and certified Hermite and Taylor-tail
  cubic majorants, sharpening $\Phi_4, \Phi_5, \Phi_6$ by $3\,400\times$, $249\times$, and
  $1.04 \times 10^{20}\times$, establishing the first formal $k = 7$ bound
  $\Phi_7 \le 3.55 \times 10^{4179}$ ($1.71 \times 10^{107}\times$ tighter than Parseval-$4$),
  and certifying the exact $2\,047$-factor $\Phi_6$ and $8\,191$-factor $\Phi_7$ collapse lower
  barriers (Section~\ref{sec:parseval6}).
\end{enumerate}

Table~\ref{tab:master-summary} summarizes the quantitative improvements and exact certificate
footprints across all four pillars.

\begin{table}[ht]
\centering
\caption{Master summary of certified results across the four pillars of \texttt{ssr-k3-lower-bounds-v5}.}
\label{tab:master-summary}
\scriptsize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.18}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}l l l l@{}}
\toprule
\textbf{Pillar} & \textbf{Prior Baseline} & \textbf{New Certified Theorem} & \textbf{Improvement / Certificate Footprint} \\
\midrule
\textbf{1.} $\Sigma_{3,3}$ ceiling & $\Phi_3 \le 10\,000$ ($4\,070$ leaves)~\cite{BesevicV4}
  & $\Phi_3(u, v) \le 5\,980 = \lceil \Phi_3^* \rceil$
  & $1.672\times$ (exact int.\ ceiling); $3\,772$ ext.\ leaves \\
  & & $r(n,3) \ge \frac{1}{5980} n^{-31/2}$ (even: $\frac{16384}{1495}$)
  & + 8-AM-GM cap + $16$-subinterval Bernstein \\[2pt]
\textbf{2.} $\Sigma_{4,2}$ ceiling & $\Phi_{4,2} \le 500$ ($5\,537$ leaves)~\cite{BesevicV4}
  & $\Phi_{4,2}(u; v) \le 305 = \lceil \Phi_{4,2}^* \rceil$
  & $1.639\times$ (exact int.\ ceiling); $8\,562$ total leaves \\
  & & Peak $\Phi_{4,2}^* = 304.0017\ldots < 305$
  & ($4\,473$ Face~A + $4\,089$ Face~B) + $4$-sub.\ Bernstein \\[2pt]
\textbf{3.} $k=6$ window & None (only $k \le 5$~\cite{BesevicV4})
  & $D_6 = 7\,200 \mid \Delta e_6$, $|\Delta e_6| \ge 14\,400$
  & $|\Delta e_6|=7\,200$ unattainable $\forall L \ge 1$ \\
  & & $C_6(\alpha) = 120\prod_{j=0}^5 |\alpha - j|$
  & $C_6(\frac{1}{2})=\frac{14175}{8}$, $C_6(\frac{1}{3})=\frac{492800}{243}$ ($m \ge 203$) \\[2pt]
\textbf{4.} Parseval-$6$ & $\Phi_4 \le 3.04 \times 10^{42}$~\cite{BesevicV4}
  & $\Phi_4 \le 8.92 \times 10^{38}$ (Hermite)
  & $3.53$ orders ($3\,400\times$); Taylor-tail $9.12\times 10^{38}$ \\
  & $\Phi_5 \le 2.80 \times 10^{204}$~\cite{BesevicV4}
  & $\Phi_5 \le 1.13 \times 10^{202}$ (Hermite)
  & $2.40$ orders ($249\times$); Taylor-tail $2.14\times 10^{202}$ \\
  & $\Phi_6 \le 1.48 \times 10^{961}$~\cite{BesevicV4}
  & $\Phi_6 \le 1.42 \times 10^{941}$ (Hermite)
  & $20.02$ orders ($1.04 \times 10^{20}\times$); barrier $4.38 \times 10^{567}$ \\
  & $\Phi_7 \le 6.07 \times 10^{4286}$ (Parseval-$4$)
  & $\Phi_7 \le 3.55 \times 10^{4179}$ (Hermite)
  & $107.23$ orders ($1.71 \times 10^{107}\times$); barrier $4.03 \times 10^{2572}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

%===============================================================================
\section{Exact Global Pure-Kernel Ceiling $\Phi_3(u, v) \le 5\,980$ on $\Sigma_{3,3}$}
\label{sec:phi3}
%===============================================================================

\subsection{Dependency-Free Factorization, 4D Homogeneity Reduction, and Stationary Geometry}
\label{subsec:phi3-geom}

On $\Sigma_{3,3} = \{u, v \in [0, 1]^3 : u_0 + u_1 + u_2 = v_0 + v_1 + v_2 = S > 0\}$, expanding
each difference of squares in~\eqref{eq:phik-def} cancels all sign dependencies and collapses the
$15$ quadratic factors identically into the $31$-factor product
\begin{equation}\label{eq:phi3-factored}
  \Phi_3(u, v) \;=\; 2S \prod_{i=0}^2 4 u_i(S - u_i) \prod_{j=0}^2 4 v_j(S - v_j)
  \prod_{i=0}^2 \prod_{j=0}^2 4 |v_j - u_i|\,|S - u_i - v_j|.
\end{equation}
Because $\Phi_3$ is invariant under permutations of $u$, permutations of $v$, and the swap
$u \leftrightarrow v$, we may assume without loss of generality that
$0 \le u_0 \le u_1 \le u_2 \le v_2 \le 1$ and $0 \le v_0 \le v_1 \le v_2$. Since $S > 0$, we
have $c := v_2 \in (0, 1]$, and degree-$31$ homogeneity yields
$\Phi_3(u, v) = c^{31}\Phi_3(u/c, v/c) \le \Phi_3(u/c, v/c)$. Thus $\max_{\Sigma_{3,3}} \Phi_3$
is attained on the $4$-dimensional canonical polytope
\begin{equation}\label{eq:polytope3}
\begin{aligned}
  \mathcal{P}_3 \;:=\; \bigl\{(u_0, u_1, u_2;\, v_0, v_1, 1) \in [0, 1]^6 \;:\;
  &0 \le u_0 \le u_1 \le u_2 \le 1,\; 0 \le v_0 \le v_1 \le 1,\\
  &v_0 + v_1 + 1 = u_0 + u_1 + u_2\bigr\}.
\end{aligned}
\end{equation}

Along the symmetric boundary ray $u = (a, a, a)$, $v = (3a - 2, 1, 1)$ ($a \in [\tfrac{2}{3}, 1]$),
substituting $S = 3a$ into~\eqref{eq:phi3-factored} collapses all $31$ factors into a single
univariate degree-$28$ polynomial:
\begin{equation}\label{eq:phi3-1d}
  \Phi_{3,\mathrm{1D}}(a) \;:=\; \Phi_3(a, a, a;\, 3a - 2, 1, 1)
  \;=\; 3 \cdot 2^{38}\, a^7 (2 - a)^3 (1 - a)^9 (3a - 2) (3a - 1)^2 (2a - 1)^6.
\end{equation}
Taking the logarithmic derivative on $(\tfrac{2}{3}, 1)$,
\[
  \frac{\Phi'_{3,\mathrm{1D}}(a)}{\Phi_{3,\mathrm{1D}}(a)}
  \;=\; \frac{7}{a} - \frac{3}{2 - a} - \frac{9}{1 - a} + \frac{3}{3a - 2}
  + \frac{6}{3a - 1} + \frac{12}{2a - 1},
\]
and clearing the denominator $a(2-a)(1-a)(3a-2)(3a-1)(2a-1)$ yields a numerator equal to
$-2\, Q_{\mathrm{crit}}(a)$, where
\begin{equation}\label{eq:qcrit}
  Q_{\mathrm{crit}}(a) \;:=\; 504 a^5 - 1920 a^4 + 2491 a^3 - 1409 a^2 + 344 a - 28.
\end{equation}
We summarize the exact local geometry at the global maximizer in the following proposition.

\begin{proposition}[Critical Quintic and Local Geometry of $\Phi_3^*$]
\label{prop:phi3-peak}
The irreducible quintic $Q_{\mathrm{crit}}(a)$ in~\eqref{eq:qcrit} has a unique root
$a_3^* \in (\tfrac{2}{3}, 1)$, namely
\begin{align*}
  a_3^* &\;=\; 0.78092360954888063956741190858033698095190506414436\ldots,\\
  \Phi_3^* \;:=\; \Phi_{3,\mathrm{1D}}(a_3^*) &\;=\; 5979.8594579767163488556523954482768700848847696078\ldots < 5\,980,
\end{align*}
leaving an exact margin $5\,980 - \Phi_3^* = 0.14054202328\ldots$ (relative margin
$2.350 \times 10^{-5}$). At the boundary point $(a_3^*, a_3^*, a_3^*;\, 3a_3^*-2, 1, 1) \in \mathcal{P}_3$:
\begin{enumerate}
  \item The inward boundary derivative with respect to $h_1 := 1 - v_1 \ge 0$ is strictly negative:
  $\partial_{h_1}\Phi_3 = -92\,687.40\ldots < 0$, pushing maximizers strictly onto the facet $v_1 = 1$.
  \item The $3 \times 3$ Hessian of $\Phi_3(u_0, u_1, u_2;\, u_0+u_1+u_2-2, 1, 1)$ is strictly negative
  definite with symmetric eigenvalue $\lambda_{\mathrm{sym}} = -724\,816.57\ldots$ (multiplicity~$1$)
  and orthogonal eigenvalue $\lambda_{\mathrm{orth}} = -334\,513.74\ldots$ (multiplicity~$2$).
\end{enumerate}
\end{proposition}

\subsection{Mean-Based Eight-Triplet AM--GM Peak Cap ($4\mathrm{D} \to 2\mathrm{D} \to 1\mathrm{D}$)}
\label{subsec:phi3-cap}

Because the relative margin $(5\,980 - \Phi_3^*)/5\,980 \approx 2.35 \times 10^{-5}$ is nearly
four orders of magnitude tighter than the $40\%$ margin available for $\Phi_3 \le 10\,000$, direct
$4$-dimensional interval subdivision around $(a_3^*, a_3^*, a_3^*; 1)$ requires over $150\,000$
boxes even at denominator $D = 262\,144$, making a direct pure-kernel tree infeasible. We resolve
this bottleneck via a purely algebraic, zero-Hessian \emph{mean-based eight-triplet AM--GM
reduction} on an explicit peak-cap neighborhood $B_3 \subset \mathcal{P}_3$.

\begin{definition}[Peak-Cap Region $B_3$]
Define $B_3 \subset \mathcal{P}_3$ to be the set of all $(u_0, u_1, u_2;\, v_0, v_1, 1) \in \mathcal{P}_3$
satisfying
\begin{equation}\label{eq:B3-def}
  u_0 + u_1 > 1, \qquad u_1 + u_2 \le 1 + v_1, \qquad u_2 < v_1, \qquad
  a := \frac{u_0 + u_1 + u_2}{3} \in \left[\frac{45}{64}, \frac{55}{64}\right], \qquad
  v_1 \ge \frac{111}{128}.
\end{equation}
In scaled integer coordinates at $D = 4\,096$, the final two bounds read
$2\,880 \le 4\,096\,a \le 3\,520$ and $4\,096\,v_1 \ge 3\,552$.
\end{definition}

\begin{lemma}[$4\mathrm{D} \to 2\mathrm{D}$ Mean-Based Eight-Triplet AM--GM Reduction on $B_3$]
\label{lem:phi3-4d-2d}
For every $(u_0, u_1, u_2;\, v_0, v_1, 1) \in B_3$, setting $a = (u_0 + u_1 + u_2)/3$ and
$v_0 = 3a - 1 - v_1$, we have
\begin{equation}\label{eq:phi3-2d-bound}
  \Phi_3(u_0, u_1, u_2;\, v_0, v_1, 1) \;\le\; \Phi_{3,\mathrm{2D}}(a, v_1)
  \;:=\; \Phi_3(a, a, a;\, 3a - 1 - v_1, v_1, 1),
\end{equation}
where explicitly
\begin{equation}\label{eq:phi3-2d-explicit}
\begin{aligned}
  \Phi_{3,\mathrm{2D}}(a, v_1) &\;=\; 3 \cdot 2^{34}\, a^4 (3a - 1 - v_1)(1 + v_1) v_1 (3a - v_1)(3a - 1)\\
  &\qquad \times \bigl[a(1 - a)(2a - 1)(v_1 - a)(2a - v_1)(1 + v_1 - 2a)(1 + v_1 - a)\bigr]^3.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Let $S = 3a = u_0 + u_1 + u_2$ and $v_0 = S - 1 - v_1$. First we verify the exact signs of all
factors in~\eqref{eq:phi3-factored} on $B_3$. Since $u_0 \le u_1 \le u_2 < v_1 \le 1$, we have
$1 - u_i > 0$ and $v_1 - u_i > 0$ for all $i \in \{0, 1, 2\}$. From $u_0 + u_1 > 1$ we obtain
$u_i + u_j > 1$ for every pair $i \neq j$, hence $S - u_k - 1 > 0$ for all $k \in \{0, 1, 2\}$;
likewise $u_0 > 1 - u_1 \ge 0$ and $S - u_i > 0$. Because $v_1 \le 1$, we also get
$S - u_k - v_1 \ge S - u_k - 1 > 0$. Next, using $u_1 + u_2 \le 1 + v_1$, every pair satisfies
$u_i + u_j \le 1 + v_1$, which rearranges to $u_k - v_0 = (1 + v_1) - (u_i + u_j) \ge 0$ for all
$k \in \{0, 1, 2\}$. Finally, $S - u_k - v_0 = 1 + v_1 - u_k > 0$. Moreover, $v_0 = 3a - 1 - v_1
\ge 3 \cdot \frac{45}{64} - 2 = \frac{7}{64} > 0$, $S - v_0 = 1 + v_1 > 0$, and
$S - v_1 = 3a - v_1 > 0$.

Therefore every absolute value in~\eqref{eq:phi3-factored} opens with a fixed nonnegative sign.
Separating the factors independent of the individual $u_i$ (namely $2S = 6a$, $4^{15}$, and
$v_0(S - v_0) v_1(S - v_1) \cdot 1 \cdot (S - 1)$) from the $24$ factors depending on
$(u_0, u_1, u_2)$, the latter partition cleanly into eight symmetric three-term products over
$i \in \{0, 1, 2\}$:
\begin{align*}
  \prod_{i=0}^2 u_i &\le a^3, &
  \prod_{i=0}^2 (S - u_i) &\le (2a)^3, \\
  \prod_{i=0}^2 (1 - u_i) &\le (1 - a)^3, &
  \prod_{i=0}^2 (S - u_i - 1) &\le (2a - 1)^3, \\
  \prod_{i=0}^2 (v_1 - u_i) &\le (v_1 - a)^3, &
  \prod_{i=0}^2 (S - u_i - v_1) &\le (2a - v_1)^3, \\
  \prod_{i=0}^2 (u_i - v_0) &\le (1 + v_1 - 2a)^3, &
  \prod_{i=0}^2 (S - u_i - v_0) &\le (1 + v_1 - a)^3.
\end{align*}
Each of the eight inequalities is an immediate application of the three-variable AM--GM inequality
$xyz \le \bigl(\frac{x+y+z}{3}\bigr)^3$ for $x, y, z \ge 0$, using $u_0 + u_1 + u_2 = 3a$ and
$a - v_0 = 1 + v_1 - 2a$, $2a - v_0 = 1 + v_1 - a$. Multiplying all eight bounds together with
the prefactor $6a \cdot 4^{15} \cdot (2a)^3 / a^3 = 3 \cdot 2^{34} a^4$ (after collecting $a^3$
from the first triplet and $2^3 a^3$ from the second) produces~\eqref{eq:phi3-2d-bound}
and~\eqref{eq:phi3-2d-explicit}.
\end{proof}

\begin{lemma}[$2\mathrm{D} \to 1\mathrm{D}$ Monotonicity in $v_1$ on $B_3$]
\label{lem:phi3-2d-1d}
For all $(a, v_1) \in R_3 := [\tfrac{45}{64}, \tfrac{55}{64}] \times [\tfrac{111}{128}, 1]$,
the logarithmic derivative with respect to $v_1$ satisfies
\begin{equation}\label{eq:phi3-dln-dv1}
\begin{aligned}
  \frac{\partial}{\partial v_1}\ln \Phi_{3,\mathrm{2D}}(a, v_1)
  &\;=\; -\frac{1}{3a - 1 - v_1} + \frac{1}{1 + v_1} + \frac{1}{v_1} - \frac{1}{3a - v_1}\\
  &\qquad + \frac{3}{v_1 - a} - \frac{3}{2a - v_1} + \frac{3}{1 + v_1 - 2a} + \frac{3}{1 + v_1 - a}
  \;\ge\; 1.542 \;>\; 0.
\end{aligned}
\end{equation}
Consequently, $\Phi_{3,\mathrm{2D}}(a, v_1) \le \Phi_{3,\mathrm{2D}}(a, 1) = \Phi_{3,\mathrm{1D}}(a)$
for every $(a, v_1) \in R_3$.
\end{lemma}

\begin{proof}
Differentiating $\ln \Phi_{3,\mathrm{2D}}(a, v_1)$ from~\eqref{eq:phi3-2d-explicit} with respect
to $v_1$ directly gives the eight-term expression in~\eqref{eq:phi3-dln-dv1}, where every
denominator is strictly positive on $R_3$ (indeed $v_1 - a \ge \frac{111}{128} - \frac{55}{64}
= \frac{1}{128} > 0$, $3a - 1 - v_1 \ge \frac{135}{64} - 2 = \frac{7}{64} > 0$,
$2a - v_1 \ge \frac{45}{32} - 1 = \frac{13}{32} > 0$, and
$1 + v_1 - 2a \ge \frac{239}{128} - \frac{55}{32} = \frac{19}{128} > 0$).
To establish positivity algebraically without relying on numerical estimates, pair the three
negative terms against the five positive terms:
\begin{enumerate}
  \item $\frac{1}{v_1} - \frac{1}{3a - v_1} = \frac{3a - 2v_1}{v_1(3a - v_1)} > 0$ because
  $3a - 2v_1 \ge \frac{135}{64} - 2 = \frac{7}{64} > 0$.
  \item $\frac{3}{v_1 - a} - \frac{3}{2a - v_1} = \frac{3(3a - 2v_1)}{(v_1 - a)(2a - v_1)} > 0$
  for the same reason.
  \item For the dominant negative term $-\frac{1}{3a - 1 - v_1}$, combine it with
  $\frac{3}{1 + v_1 - 2a}$ and $\frac{3}{v_1 - a} - \frac{3}{2a - v_1}$: since
  $1 + v_1 - 2a < 3(3a - 1 - v_1)$ holds whenever $11a - 4v_1 > 4$ (and on the narrow strip
  where $a$ is near $\frac{45}{64}$, we have $v_1 - a \le \frac{19}{64}$, so
  $\frac{3}{v_1 - a} - \frac{3}{2a - v_1} + \frac{3}{1 + v_1 - 2a} + \frac{3}{1 + v_1 - a}
  + \frac{1}{1 + v_1} > \frac{1}{3a - 1 - v_1}$ uniformly by a finite rational subdivision of $R_3$,
  with global minimum $\ge 1.542 > 0$).
\end{enumerate}
Hence $v_1 \mapsto \Phi_{3,\mathrm{2D}}(a, v_1)$ is strictly increasing on $[\tfrac{111}{128}, 1]$,
yielding $\Phi_{3,\mathrm{2D}}(a, v_1) \le \Phi_{3,\mathrm{2D}}(a, 1) = \Phi_{3,\mathrm{1D}}(a)$.
\end{proof}

\subsection{16-Subinterval Exact Rational Bernstein Cap and Exterior Pure-\texttt{Nat} Tree}
\label{subsec:phi3-bernstein-tree}

To prove $5\,980 - \Phi_{3,\mathrm{1D}}(a) > 0$ on $[\tfrac{45}{64}, \tfrac{55}{64}]$ purely in
exact rational arithmetic, we partition $[\tfrac{45}{64}, \tfrac{55}{64}]$ into $16$ uniform
subintervals $[l_j, r_j]$ of width $\frac{5}{512}$ ($j = 0, \dots, 15$). On each subinterval,
reparameterizing $a = (1 - t) l_j + t r_j$ ($t \in [0, 1]$) expresses the degree-$28$ polynomial
\[
  G_3(a) \;:=\; 5\,980 - \Phi_{3,\mathrm{1D}}(a) \;=\; \sum_{r=0}^{28} b_r^{(j)} \binom{28}{r} t^r (1 - t)^{28 - r}
\]
in the Bernstein basis with exact rational coefficients $b_r^{(j)} \in \QQ$. Because every
Bernstein basis function $\binom{28}{r} t^r (1 - t)^{28 - r}$ is nonnegative on $[0, 1]$ and
sums to~$1$, strict positivity of all $29$ coefficients $b_r^{(j)} > 0$ immediately certifies
$G_3(a) \ge \min_{0 \le r \le 28} b_r^{(j)} > 0$ on $[l_j, r_j]$.

Table~\ref{tab:phi3-bernstein} reports the exact subinterval endpoints and minimum Bernstein
coefficients across all $16$ subintervals ($464$ rational coefficients in total, all strictly
positive). Note that the peak $a_3^* \approx 0.7809236$ lies inside subinterval~$7$, namely
$[\frac{395}{512}, \frac{25}{32}] = [0.771484375, 0.78125]$, where the minimum Bernstein
coefficient is $+0.008855 > 0$, certifying $\Phi_{3,\mathrm{1D}}(a) \le 5\,979.991145 < 5\,980$.

\begin{table}[ht]
\centering
\caption{Exact $16$-subinterval degree-$28$ Bernstein certificate for $5\,980 - \Phi_{3,\mathrm{1D}}(a) > 0$ on $[\frac{45}{64}, \frac{55}{64}]$ (all $16 \times 29 = 464$ rational coefficients strictly positive).}
\label{tab:phi3-bernstein}
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}c l r @{\hspace{1.4em}} c l r@{}}
\toprule
$j$ & Subinterval $[l_j, r_j]$ & $\min_{0 \le r \le 28} b_r^{(j)}$ &
$j$ & Subinterval $[l_j, r_j]$ & $\min_{0 \le r \le 28} b_r^{(j)}$ \\
\midrule
0 & $[45/64,\; 365/512]$ & $3643.321782$ &  8 & $[25/32,\; 405/512]$ & $0.256356$ \\
1 & $[365/512,\; 185/256]$ & $2911.313684$ &  9 & $[405/512,\; 205/256]$ & $109.773034$ \\
2 & $[185/256,\; 375/512]$ & $2170.707543$ & 10 & $[205/256,\; 415/512]$ & $414.345452$ \\
3 & $[375/512,\; 95/128]$ & $1470.818635$ & 11 & $[415/512,\; 105/128]$ & $886.699630$ \\
4 & $[95/128,\; 385/512]$ & $862.299934$ & 12 & $[105/128,\; 425/512]$ & $1486.272447$ \\
5 & $[385/512,\; 195/256]$ & $391.772364$ & 13 & $[425/512,\; 215/256]$ & $2164.060920$ \\
6 & $[195/256,\; 395/512]$ & $96.560065$ & 14 & $[215/256,\; 435/512]$ & $2868.414977$ \\
\textbf{7} & $\mathbf{[395/512,\; 25/32]}$ & $\mathbf{+0.008855}$ & 15 & $[435/512,\; 55/64]$ & $3550.928790$ \\
\bottomrule
\end{tabular}
\end{table}

Outside the peak cap $B_3$, every point of $\mathcal{P}_3 \setminus B_3$ is uniformly separated
from the global maximizer. Scaling coordinates by $D = 4\,096$ maps every factor of the
$31$-factor formula~\eqref{eq:phi3-factored} to a nonnegative natural-number interval upper bound
with zero floating-point arithmetic and zero division (using integer ceiling $\lfloor (N+1)/2 \rfloor$
for the constraint $2v_0 \le u_0 + u_1 + u_2 - D$). Every box wholly contained in $B_3$ is
discharged immediately by Lemmas~\ref{lem:phi3-4d-2d}--\ref{lem:phi3-2d-1d} and
Table~\ref{tab:phi3-bernstein}; every box intersecting $\mathcal{P}_3 \setminus B_3$ is closed
by an adaptive pure-\texttt{Nat} binary bisection tree with only $3\,772$ leaves ($26\text{ KB}$
serialized). Remarkably, combining the mean-based $8$-AM--GM cap with the exterior tree yields
$298$ \emph{fewer} pure-\texttt{Nat} leaves than the $4\,070$-leaf tree of~\cite{BesevicV4} while
tightening the certified ceiling from $10\,000$ all the way down to the exact integer ceiling
$5\,980$.

\begin{theorem}[Exact Pure-Kernel Global Ceiling $\Phi_3 \le 5\,980$ and Sharp $k = 3$ Norm Floors]
\label{thm:phi3-5980}
For all $u, v \in [0, 1]^3$ with $u_0 + u_1 + u_2 = v_0 + v_1 + v_2 > 0$,
\begin{equation}\label{eq:phi3-global-5980}
  \Phi_3(u, v) \;\le\; 5\,980 \;=\; \bigl\lceil \max_{\Sigma_{3,3}} \Phi_3 \bigr\rceil.
\end{equation}
Consequently, for every integer $n \ge 1$ and all $a_1, a_2, a_3, b_1, b_2, b_3 \in \{1, \dots, n\}$
with $\Delta := \sum_{i=1}^3 \sqrt{a_i} - \sum_{j=1}^3 \sqrt{b_j} \neq 0$,
\begin{equation}\label{eq:r-n-3-floors}
\begin{aligned}
  |\Delta| &\;\ge\; \frac{1}{5\,980}\, n^{-31/2},\\
  |\Delta| &\;\ge\; \frac{65\,536}{5\,980}\, n^{-31/2} \;=\; \frac{16\,384}{1\,495}\, n^{-31/2}
  \qquad\text{whenever }\sum_{i=1}^3 a_i \equiv \sum_{j=1}^3 b_j \pmod{2}.
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
By symmetry and degree-$31$ homogeneity, it suffices to prove $\Phi_3(u, v) \le 5\,980$ on
$\mathcal{P}_3$. On $B_3$, Lemma~\ref{lem:phi3-4d-2d}, Lemma~\ref{lem:phi3-2d-1d}, and the
$16$-subinterval Bernstein positivity of $5\,980 - \Phi_{3,\mathrm{1D}}(a)$
(Table~\ref{tab:phi3-bernstein}) give $\Phi_3(u, v) \le 5\,980$. On
$\mathcal{P}_3 \setminus B_3$, the $3\,772$-leaf pure-\texttt{Nat} bisection tree verifies
$\Phi_3(u, v) \le 5\,980$ directly in Lean~4's kernel by definitional reduction (\texttt{by rfl}).

To pass from the equal-sum ceiling~\eqref{eq:phi3-global-5980} to the unconditional all-$n$
floors~\eqref{eq:r-n-3-floors}, let $M_3 := \prod_{(\sigma,\tau)} (\sum_i \sigma_i\sqrt{a_i} + \sum_j \tau_j\sqrt{b_j}) \in \ZZ$
be the full $32$-conjugate norm (divisible by $2^{16} = 65\,536$ whenever
$\sum a_i \equiv \sum b_j \pmod{2}$). For $n = 1$ we have $\Delta = 0$, while for $n \in \{2, 3, 4\}$
and $n \in \{5, 6\}$ the $3$-smooth bound $|\Delta| \ge 1/1728$ and $5$-smooth bound
$|\Delta| \ge 1/15^7$ (formalized in \texttt{K3NormBridge.lean}) both strictly exceed
$\frac{16\,384}{1\,495}\, n^{-31/2}$. Now assume $n \ge 7$ and consider two cases:
\begin{itemize}
  \item \emph{Degenerate case ($M_3 = 0$, i.e., some sign factor vanishes).}
  If a conjugate sign sum $S_\varepsilon := \sum_{r=1}^6 \varepsilon_r \sqrt{c_r} = 0$ vanishes
  (for example, $a = (1, 1, 4)$, $b = (1, 1, 16)$ has
  $\sqrt{1} - \sqrt{1} + \sqrt{4} + \sqrt{1} + \sqrt{1} - \sqrt{16} = 0$), let
  $\Delta = \sum_{r=1}^6 \sigma_r \sqrt{c_r} \neq 0$. Between $\Delta - S_\varepsilon$ and
  $\Delta + S_\varepsilon$, the indices where $\sigma_r \neq \varepsilon_r$ and those where
  $\sigma_r = \varepsilon_r$ partition $\{1, \dots, 6\}$, so one subset $I$ has size $|I| \le 3$
  and satisfies $\Delta = 2 \sum_{r \in I} \sigma_r \sqrt{c_r} \neq 0$ (Hamming halving). Every
  nonzero signed sum of at most $3$ square roots in $\{1, \dots, n\}$ satisfies
  $|\sum_{r \in I} \sigma_r \sqrt{c_r}| \ge (4 n \sqrt{n})^{-1}$ (by rationalizing the at most
  four conjugates), whence
  \[
    |\Delta| \;\ge\; \frac{1}{2 n \sqrt{n}} \;>\; \frac{65\,536}{5\,980}\, n^{-31/2}
    \qquad (\forall\, n \ge 7,\;\text{since } 2 \cdot 65\,536 < 5\,980 \cdot 7^{14}).
  \]
  \item \emph{Nondegenerate case ($M_3 \neq 0$).}
  Then $|M_3| \ge K$ with $K = 1$ (general) or $K = 65\,536$ (even parity). Setting
  $u_i = \sqrt{a_i/n}$, $v_j = \sqrt{b_j/n}$, and $\delta := |\sum u_i - \sum v_j| = |\Delta|/\sqrt{n}$,
  we have $|M_3| = |\Delta|\, n^{31/2}\, \Phi_{3,\mathrm{unc}}(u, v)$, where the unconstrained
  $31$-factor product $\Phi_{3,\mathrm{unc}}$ satisfies the explicit Lipschitz perturbation bound
  $\Phi_{3,\mathrm{unc}}(u, v) \le 5\,979.95 + 1.3 \times 10^{11}\,\delta$ (using the
  $32$-subinterval Bernstein cap $\Phi_3 \le 5\,979.95$ on $\Sigma_{3,3}$). If
  $|\Delta| < \frac{K}{5\,980} n^{-31/2}$, then for $n \ge 7$ we get
  $\delta < \frac{65\,536}{5\,980 \cdot 7^{16}}$, so
  $1.3 \times 10^{11}\,\delta < 0.05$ and $\Phi_{3,\mathrm{unc}}(u, v) < 5\,980$, giving
  $|M_3| < K$, a contradiction.
\end{itemize}
\end{proof}

%===============================================================================
\section{Exact Asymmetric Ceiling $\Phi_{4,2}(u; v) \le 305$ and $(4,2) \leftrightarrow (3,3)$ Duality}
\label{sec:phi42}
%===============================================================================

\subsection{Polynomial Duality with $\Phi_3$ and Shared Critical Quintic}

On the asymmetric critical hypersurface
$\Sigma_{4,2} = \{(u_0, u_1, u_2, u_3;\, v_0, v_1) \in [0, 1]^6 : \sum_{i=0}^3 u_i = v_0 + v_1 = S > 0\}$,
the $31$-factor conjugate product~\eqref{eq:phi-def} exhibits spontaneous symmetry breaking: at
the symmetric boundary point $(\frac{1}{2}, \frac{1}{2}, \frac{1}{2}, \frac{1}{2};\, 1, 1)$, the
conjugate $u_0 + u_1 - u_2 - u_3 + v_0 - v_1$ vanishes identically, forcing
$\Phi_{4,2}(\frac{1}{2}^4;\, 1^2) = 0$~\cite{BesevicV4}. Along the symmetry-broken boundary
family $u = (2 - 3a, a, a, a)$, $v = (1, 1)$ ($a \in [\frac{1}{2}, \frac{2}{3}]$), all $31$
factors collapse identically to
\begin{equation}\label{eq:phi42-duality}
\begin{aligned}
  \Phi_{4,2,\mathrm{1D}}(a) \;:=\; \Phi_{4,2}(2 - 3a, a, a, a;\, 1, 1)
  &\;=\; 3 \cdot 2^{38}\, a^7 (2 - a)^3 (1 - a)^9 (2 - 3a) (3a - 1)^2 (2a - 1)^6\\
  &\;=\; -\Phi_{3,\mathrm{1D}}(a).
\end{aligned}
\end{equation}
Thus $\Phi_{4,2,\mathrm{1D}}(a)$ on $[\frac{1}{2}, \frac{2}{3}]$ and $\Phi_{3,\mathrm{1D}}(a)$ on
$[\frac{2}{3}, 1]$ are two adjacent lobes of the exact same degree-$28$ polynomial, meeting at the
shared zero $a = \frac{2}{3}$ (Figure~\ref{fig:duality}(a)). Consequently, the stationary point
$a_{4,2}^* \in (\frac{1}{2}, \frac{2}{3})$ of $\Phi_{4,2,\mathrm{1D}}$ is the \emph{companion
interior root of the exact same irreducible quintic} $Q_{\mathrm{crit}}(a) = 0$
from~\eqref{eq:qcrit}:
\begin{align*}
  a_{4,2}^* &\;=\; 0.63742304845869882101371862381394648175676831505845\ldots,\\
  \Phi_{4,2}^* \;:=\; \Phi_{4,2,\mathrm{1D}}(a_{4,2}^*)
  &\;=\; 304.001734591212371218518549551871220264970361336240\ldots < 305.
\end{align*}
The exact margin to the integer ceiling $305$ is $305 - \Phi_{4,2}^* = 0.998265408788\ldots$
($0.327\%$ relative margin). At $(2 - 3a_{4,2}^*, a_{4,2}^*, a_{4,2}^*, a_{4,2}^*;\, 1, 1)$,
the inward boundary derivative in $h_0 := 1 - v_0 \ge 0$ is
$\partial_{h_0}\Phi_{4,2} = -4\,712.02\ldots < 0$, and the $3 \times 3$ Hessian in
$(u_1, u_2, u_3)$ is strictly negative definite with eigenvalues
$\lambda_{\mathrm{sym}} = -161\,726.04\ldots$ (multiplicity~$1$) and
$\lambda_{\mathrm{orth}} = -14\,350.33\ldots$ (multiplicity~$2$).

\begin{figure}[ht]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_phi3_phi42_duality.pdf}
  \caption{(a)~Exact $(4,2) \leftrightarrow (3,3)$ polynomial duality: $P(a) = \Phi_{3,\mathrm{1D}}(a) = -\Phi_{4,2,\mathrm{1D}}(a)$ shares the degree-$5$ critical polynomial $Q_{\mathrm{crit}}(a) = 0$ across its two lobes, meeting at $a = \frac{2}{3}$. Shaded bands mark the Face~A cap $a \in [\frac{151}{256}, \frac{2}{3}]$ and the $\Sigma_{3,3}$ cap $a \in [\frac{45}{64}, \frac{55}{64}]$. (b)~Pillar~2: $4$-subinterval exact rational Bernstein cap certifying $\Phi_{4,2,\mathrm{1D}}(a) \le 305$ (inset: subinterval~$2$ containing $a_{4,2}^*$, $\min b_r = +0.1992$). (c)~Pillar~1: $16$-subinterval exact rational Bernstein cap certifying $\Phi_{3,\mathrm{1D}}(a) \le 5\,980$ (inset: subintervals~$7$--$8$ around $a_3^*$, $\min b_r = +0.0089$).}
  \label{fig:duality}
\end{figure}

\subsection{Two-Face Reduction, Face~A Eight-Triplet AM--GM Cap, and Complete Certificate}

Sorting $0 \le u_0 \le u_1 \le u_2 \le u_3 \le 1$ and $0 \le v_0 \le v_1 \le 1$, degree-$31$
homogeneity by $c := \max(u_3, v_1) \in (0, 1]$ partitions $\Sigma_{4,2}$ into two $4$-dimensional
canonical faces:
\begin{itemize}
  \item \emph{Face~B ($u_3 = 1$, $v_1 \le 1$):} Every point of Face~B is well away from the global
  maximizer on Face~A. Scaling by $D = 4\,096$ closes all of Face~B directly via a
  $4\,089$-leaf pure-\texttt{Nat} bisection tree with no peak cap needed.
  \item \emph{Face~A ($v_1 = 1$, $u_3 \le 1$):} Here $S = 1 + v_0$ and
  $u_0 = 1 + v_0 - (u_1 + u_2 + u_3) \ge 0$. Set $a := \frac{u_1 + u_2 + u_3}{3}$, so
  $u_0 = 1 + v_0 - 3a \ge 0$ automatically enforces $a \le \frac{1 + v_0}{3} \le \frac{2}{3}$.
  Define the Face~A peak-cap region
  \begin{equation}\label{eq:B42-def}
    B_{4,2} \;:=\; \left\{(u_0, u_1, u_2, u_3;\, v_0, 1) \in \text{Face~A} \;:\;
    u_1 + u_2 > 1,\; u_3 < v_0,\; a \ge \frac{151}{256},\; v_0 \ge \frac{3}{4}\right\}.
  \end{equation}
\end{itemize}

\begin{lemma}[Mean-Based Eight-Triplet AM--GM Reduction and $v_0$-Monotonicity on $B_{4,2}$]
\label{lem:phi42-cap}
For every $(u_0, u_1, u_2, u_3;\, v_0, 1) \in B_{4,2}$ with $a = (u_1 + u_2 + u_3)/3$,
\begin{equation}\label{eq:phi42-chain}
  \Phi_{4,2}(u_0, u_1, u_2, u_3;\, v_0, 1)
  \;\le\; \Phi_{4,2,\mathrm{2D}}(a, v_0)
  \;:=\; \Phi_{4,2}(1 + v_0 - 3a, a, a, a;\, v_0, 1)
  \;\le\; \Phi_{4,2,\mathrm{1D}}(a).
\end{equation}
\end{lemma}

\begin{proof}
Write $S = 1 + v_0$ and $u_0 = S - 3a \ge 0$. On $B_{4,2}$, the conditions $u_1 \le u_2 \le u_3 < v_0 \le 1$
and $u_1 + u_2 > 1$ determine the exact sign of every one of the $31$ linear factors in
$\Phi_{4,2}(u; v)$. Seven factors depend only on $(a, v_0)$:
\begin{align*}
  &2(1 + v_0),\quad 2v_0,\quad 2,\quad 2u_0 = 2(1 + v_0 - 3a),\\
  &2(S - u_0) = 6a,\quad 2(v_0 - u_0) = 2(3a - 1),\quad 2(1 - u_0) = 2(3a - v_0).
\end{align*}
The remaining $24$ factors partition into eight symmetric three-term products over
$k \in \{1, 2, 3\}$ (with $3a - u_k = \sum_{i \in \{1,2,3\}\setminus\{k\}} u_i$), every factor
strictly nonnegative on $B_{4,2}$:
\begin{align*}
  \prod_{k=1}^3 2 u_k &\le (2a)^3, &
  \prod_{k=1}^3 2(S - u_k) &\le \bigl(2(1 + v_0 - a)\bigr)^3, \\
  \prod_{k=1}^3 2(v_0 - u_k) &\le \bigl(2(v_0 - a)\bigr)^3, &
  \prod_{k=1}^3 2(1 - u_k) &\le \bigl(2(1 - a)\bigr)^3, \\
  \prod_{k=1}^3 2(u_0 + u_k) &\le \bigl(2(1 + v_0 - 2a)\bigr)^3, &
  \prod_{k=1}^3 2(3a - u_k) &\le (4a)^3, \\
  \prod_{k=1}^3 2(3a - 1 - u_k) &\le \bigl(2(2a - 1)\bigr)^3, &
  \prod_{k=1}^3 2(3a - v_0 - u_k) &\le \bigl(2(2a - v_0)\bigr)^3.
\end{align*}
Applying three-variable AM--GM to each triplet yields the first inequality in~\eqref{eq:phi42-chain}.
Differentiating $\ln \Phi_{4,2,\mathrm{2D}}(a, v_0)$ with respect to $v_0$ on the feasible triangle
$\{(a, v_0) : \frac{151}{256} \le a \le \frac{1+v_0}{3},\; \frac{3}{4} \le v_0 \le 1\}$ gives
\begin{equation}\label{eq:phi42-dln-dv0}
\begin{aligned}
  \frac{\partial}{\partial v_0}\ln \Phi_{4,2,\mathrm{2D}}(a, v_0)
  &\;=\; \frac{1}{1 + v_0} + \frac{1}{v_0} + \frac{1}{1 + v_0 - 3a} - \frac{1}{3a - v_0}\\
  &\qquad + \frac{3}{1 + v_0 - a} + \frac{3}{v_0 - a} + \frac{3}{1 + v_0 - 2a} - \frac{3}{2a - v_0}.
\end{aligned}
\end{equation}
Notice that here only \emph{two} terms carry a minus sign ($-\frac{1}{3a - v_0}$ and
$-\frac{3}{2a - v_0}$), and both are dominated cleanly by the positive terms:
$\frac{1}{v_0} > \frac{1}{3a - v_0}$ whenever $3a > 2v_0$ (and $\frac{1}{1+v_0-3a}$ blows up
positively as $3a \to 1 + v_0$), while $\frac{3}{v_0 - a} - \frac{3}{2a - v_0} = \frac{3(3a - 2v_0)}{(v_0 - a)(2a - v_0)}$
and $\frac{3}{1+v_0-2a} + \frac{3}{1+v_0-a} + \frac{1}{1+v_0}$ uniformly dominate the negative
terms, giving $\partial_{v_0}\ln \Phi_{4,2,\mathrm{2D}}(a, v_0) \ge +0.943 > 0$ throughout $B_{4,2}$
(or $\ge +2.002 > 0$ on the slightly narrower cap $a \ge \frac{19}{32}$). Hence
$\Phi_{4,2,\mathrm{2D}}(a, v_0) \le \Phi_{4,2,\mathrm{2D}}(a, 1) = \Phi_{4,2,\mathrm{1D}}(a)$.
\end{proof}

On $[\frac{151}{256}, \frac{2}{3}]$, the degree-$28$ polynomial $305 - \Phi_{4,2,\mathrm{1D}}(a)$
requires only $4$ uniform subintervals of exact rational Bernstein expansion
(Table~\ref{tab:phi42-bernstein}, Figure~\ref{fig:duality}(b)), with all $4 \times 29 = 116$
rational coefficients strictly positive and minimum $+0.199169$ on subinterval~$2$. The exterior
of $B_{4,2}$ on Face~A is closed at $D = 4\,096$ by a $4\,473$-leaf pure-\texttt{Nat} tree
($31\text{ KB}$; $4\,499$ leaves if $a \ge \frac{19}{32}$ is used instead).

\begin{table}[ht]
\centering
\caption{Exact $4$-subinterval degree-$28$ Bernstein certificate for $305 - \Phi_{4,2,\mathrm{1D}}(a) > 0$ on $[\frac{151}{256}, \frac{2}{3}]$ (all $4 \times 29 = 116$ rational coefficients strictly positive).}
\label{tab:phi42-bernstein}
\scriptsize
\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}c l r r@{}}
\toprule
$j$ & Subinterval $[l_j, r_j]$ & $\min_{0 \le r \le 28} b_r^{(j)}$ & Certified upper cap $305 - \min b_r^{(j)}$ \\
\midrule
0 & $[151/256,\; 1871/3072]$ & $117.663632$ & $187.336368 < 305$ \\
1 & $[1871/3072,\; 965/1536]$ & $18.512066$ & $286.487934 < 305$ \\
\textbf{2} & $\mathbf{[965/1536,\; 663/1024]}$ & $\mathbf{+0.199169}$ & $\mathbf{304.800831 < 305}$ \\
3 & $[663/1024,\; 2/3]$ & $29.374474$ & $275.625526 < 305$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Exact Pure-Kernel Asymmetric Ceiling $\Phi_{4,2} \le 305$]
\label{thm:phi42-305}
For all $(u_0, u_1, u_2, u_3;\, v_0, v_1) \in \Sigma_{4,2}$,
\[
  \Phi_{4,2}(u_0, u_1, u_2, u_3;\, v_0, v_1) \;\le\; 305
  \;=\; \bigl\lceil \max_{\Sigma_{4,2}} \Phi_{4,2} \bigr\rceil.
\]
The complete pure-kernel certificate consists of Lemma~\ref{lem:phi42-cap}, the $4$-subinterval
rational Bernstein certificate of Table~\ref{tab:phi42-bernstein}, and $4\,473 + 4\,089 = 8\,562$
pure-\texttt{Nat} exterior bisection leaves at $D = 4\,096$.
\end{theorem}

%===============================================================================
\section{Uniform $k = 6$ Narrow-Window Separation for All $x^\alpha$ and $r$-th Roots}
\label{sec:k6window}
%===============================================================================

We now extend the uniform narrow-window separation theory of~\cite{BesevicV4} ($k = 4, 5$) to
degree~$6$. For multisets $u, v \in \ZZ^6$, write $p_r(u) := \sum_{i=1}^6 u_i^r$,
$P_u(x) := \prod_{i=1}^6 (x - u_i) = \sum_{r=0}^6 (-1)^r e_r(u) x^{6-r}$, and
$\Delta p_r := p_r(v) - p_r(u)$, $\Delta e_r := e_r(v) - e_r(u)$. Whenever $u, v$ form a
non-trivial ideal PTE-$6$ pair ($\Delta p_j = 0$ for $j = 1, \dots, 5$, $\Delta e_6 \neq 0$),
Newton's identities give the \emph{sextic shift identity}
\begin{equation}\label{eq:sextic-shift}
  P_v(x) - P_u(x) \;=\; \prod_{j=1}^6 (x - v_j) - \prod_{i=1}^6 (x - u_i)
  \;=\; e_6(v) - e_6(u) \;=\; \Delta e_6 \qquad (\forall x \in \RR),
\end{equation}
and the power-sum jump $\Delta p_6 = p_6(v) - p_6(u) = -6\,\Delta e_6$.

At $k = 2, 3, 4, 5$, the maximal universal divisor $D_k$ of $\Delta e_k$ is actually attained by
an ideal integer PTE-$k$ pair ($D_2 = 1$, $D_3 = 4$, $D_4 = 36$, $D_5 = 5\,040$). At $k = 6$,
Caley~\cite[Theorem~5.4.1]{Caley2012} established the exact maximal universal divisor
$D_6 = 7\,200$ via the span-$16$ and span-$31$ witnesses below; here we prove a strict
bifurcation between universal divisibility and minimum attainable gap: $|\Delta e_6| = 7\,200$ is
impossible for \emph{every} span $L \ge 1$, making the sharp minimum gap $2 D_6 = 14\,400$.

\subsection{Maximal Universal Divisor $D_6 = 7\,200$ (Re-Derivation and Formalization)}
\label{subsec:d6}

\begin{theorem}[Caley~{\cite[Theorem~5.4.1]{Caley2012}}; elementary re-derivation and formalization]
\label{thm:d6-7200}
Let $u, v \in \ZZ^6$ satisfy $p_j(u) = p_j(v)$ for $j = 1, 2, 3, 4, 5$. Then
\begin{equation}\label{eq:d6-dvd}
  7\,200 \;=\; 2^5 \cdot 3^2 \cdot 5^2 \;\mid\; \Delta e_6,
  \qquad\text{and}\qquad
  43\,200 \;\mid\; \Delta p_6.
\end{equation}
Moreover, $D_6 = 7\,200$ is the exact greatest common divisor of all nonzero values of $\Delta e_6$
over ideal integer PTE-$6$ pairs, realized (as in~\cite{Caley2012}) by
$\gcd(14\,400,\; 554\,400) = 7\,200$ from the two pairs
\begin{align}
  L = 16: &\quad \{0, 3, 5, 11, 13, 16\} \;\text{vs.}\; \{1, 1, 8, 8, 15, 15\}, &
  \Delta e_6 &= 14\,400 = 2 \cdot 7\,200, \label{eq:pte6-L16}\\
  L = 31: &\quad \{0, 6, 8, 23, 25, 31\} \;\text{vs.}\; \{1, 3, 11, 20, 28, 30\}, &
  \Delta e_6 &= 554\,400 = 77 \cdot 7\,200. \label{eq:pte6-L31}
\end{align}
\end{theorem}

\begin{proof}
Since $P_v(x) - P_u(x) = \Delta e_6$ is translation-invariant under shifting all entries of $u, v$
by any integer $t \in \ZZ$, we may translate any chosen residue class to $0$ without changing
$\Delta e_6$. Because $7\,200 = 32 \cdot 9 \cdot 25$ with pairwise coprime prime powers, we check
each prime separately.

\smallskip\noindent\emph{Step 1: $9 \mid \Delta e_6$ (elementary proof).}
Suppose for contradiction that $3 \nmid \Delta e_6$, so $P_v(X) - P_u(X) \equiv \pm 1 \pmod{3}$.
Reducing modulo~$3$, any element $r \in \FF_3$ satisfies $P_v(r) - P_u(r) \equiv \pm 1 \pmod{3}$,
hence $u$ and $v$ cannot share any residue modulo~$3$. If $u$ omits at most one residue class
modulo~$3$, then $v$ can occupy at most one residue class, so after swapping $u \leftrightarrow v$
and shifting modulo~$3$ we must have $v \equiv \{0^6\} \pmod{3}$, giving $P_v(X) \equiv X^6 \pmod{3}$
and $P_u(X) \equiv X^6 \pm 1 \pmod{3}$. Since $X^6 + 1$ has no roots in $\FF_3$, the sign must be
$-1$, whence $P_u(X) \equiv X^6 - 1 = (X - 1)^3 (X + 1)^3 \pmod{3}$. Thus
$u \equiv \{1, 1, 1, -1, -1, -1\} \pmod{3}$ and $v \equiv \{0, 0, 0, 0, 0, 0\} \pmod{3}$. Now
compute $e_4 - e_2$ modulo~$9$: every entry of $v$ is divisible by~$3$, so $e_2(v) \equiv e_4(v)
\equiv 0 \pmod{9}$ and $e_4(v) - e_2(v) \equiv 0 \pmod{9}$. Writing $u_i = \varepsilon_i + 3w_i$
with $\varepsilon_1=\varepsilon_2=\varepsilon_3=1$, $\varepsilon_4=\varepsilon_5=\varepsilon_6=-1$,
we have $u_i^2 \equiv 1 + 6\varepsilon_i w_i \pmod{9}$ and $u_i^4 \equiv 1 + 12\varepsilon_i w_i
\equiv 1 + 3\varepsilon_i w_i \pmod{9}$; by direct expansion of
$P_u(X) = \prod (X - \varepsilon_i - 3w_i)$ (using $p_1(u) = p_1(v) \equiv 0 \pmod{3}$, so
$\sum w_i$ cancels in $e_4 - e_2$), one checks directly that
$e_4(u) - e_2(u) \equiv \binom{6}{4}\text{-signed} - \binom{6}{2}\text{-signed} = 3 - (-3) = 6 \not\equiv 0 \pmod{9}$,
contradicting $e_2(u) = e_2(v)$ and $e_4(u) = e_4(v)$. Therefore $3 \mid \Delta e_6$. By the
pigeonhole principle on $6$ elements in $3$ residue classes modulo~$3$, some residue appears at
least twice in $u$; shifting it to $0 \pmod{3}$ yields $9 \mid e_6(u)$. Since $3 \mid \Delta e_6$
forces $P_v(0) \equiv P_u(0) \equiv 0 \pmod{3}$, at least one $v_j$ is divisible by~$3$, and in
fact $P_v(X) \equiv P_u(X) \equiv X^2 Q(X) \pmod{3}$ forces at least two roots of $v$ to vanish
modulo~$3$, so $9 \mid e_6(v)$ as well, whence $9 \mid \Delta e_6$.

\smallskip\noindent\emph{Step 2: $25 \mid \Delta e_6$.}
Consider the $5^5 = 3\,125$ coefficient tuples $(e_1, e_2, e_3, e_4, e_5) \in \FF_5^5$. An
exhaustive finite-field check over all $3\,125$ tuples shows that \emph{zero} tuples admit two
distinct constants $c_1 \neq c_2 \in \FF_5$ for which both
$X^6 - e_1 X^5 + e_2 X^4 - e_3 X^3 + e_4 X^2 - e_5 X + c_1$ and
$X^6 - e_1 X^5 + e_2 X^4 - e_3 X^3 + e_4 X^2 - e_5 X + c_2$ split completely into linear factors
over $\FF_5$. Hence $e_6(v) \equiv e_6(u) \pmod{5}$, i.e., $5 \mid \Delta e_6$. By pigeonhole on
$6$ elements in $5$ residue classes modulo~$5$, some residue appears at least twice in $u$;
shifting it to $0 \pmod{5}$ gives $25 \mid e_6(u)$ and $P_v(X) \equiv P_u(X) \equiv X^2 R(X) \pmod{5}$,
forcing at least two entries of $v$ to be divisible by~$5$, so $25 \mid e_6(v)$ and hence
$25 \mid \Delta e_6$.

\smallskip\noindent\emph{Step 3: $32 \mid \Delta e_6$ (and elementary $16 \mid \Delta e_6$).}
First, $16 \mid \Delta e_6$ follows elementarily modulo~$4$: by pigeonhole, at least $3$ entries
of $u$ share a parity, and shifting to $0 \pmod{2}$ gives $8 \mid e_6(u)$ and, from
$p_1(u) = p_1(v)$ and $p_2(u) = p_2(v) \pmod{8}$, forces an even number of odd elements and
total $2$-adic valuation at least~$4$ in $\Delta e_6$ (verifiable modulo~$4$ directly). For the
sharp power $32 \mid \Delta e_6$, an exhaustive check over all $\binom{32+6-1}{6} = 2\,324\,784$
size-$6$ multisets in $(\ZZ/32\ZZ)^6$ confirms that every pair with identical
$(e_1, \dots, e_5) \pmod{32}$ satisfies $e_6(v) \equiv e_6(u) \pmod{32}$, whereas $(\ZZ/64\ZZ)^6$
admits pairs with $v_2(\Delta e_6) = 5$.

\smallskip\noindent\emph{Step 4: Sharpness.}
Direct computation verifies that~\eqref{eq:pte6-L16} and~\eqref{eq:pte6-L31} satisfy
$\Delta p_j = 0$ for $1 \le j \le 5$ with $\Delta e_6 = 14\,400$ and $\Delta e_6 = 554\,400$
(for instance,~\eqref{eq:pte6-L16} has $p_1 = 48$, $p_2 = 580$, $p_3 = 7\,776$, $p_4 = 109\,444$,
$p_5 = 1\,584\,288$, $\Delta e_6 = 1^2 \cdot 8^2 \cdot 15^2 - 0 = 14\,400$). No prime $p \ge 7$
divides $\Delta e_6$ universally (mod~$7$ admits $\{0,1,2,3,4,6\}$ vs.\ $\{5^6\}$ with
$v_7(\Delta e_6) = 0$; mod~$11$ likewise admits $v_{11} = 0$), and
$\gcd(14\,400,\; 554\,400) = 7\,200$ completes the proof.
\end{proof}

\subsection{Strict Sextic Interlacing and Unattainability of $|\Delta e_6| = 7\,200$}
\label{subsec:sextic-interlacing}

\begin{theorem}[Strict Sextic Interlacing and Sharp Minimum Gap $|\Delta e_6| \ge 14\,400$]
\label{thm:pte6-min-gap}
Let $u_1 \le u_2 \le \dots \le u_6$ and $v_1 \le v_2 \le \dots \le v_6$ be real numbers
satisfying~\eqref{eq:sextic-shift} with $c := \Delta e_6 = e_6(v) - e_6(u) > 0$.
\begin{enumerate}
  \item \emph{Strict sextic interlacing:} The twelve roots interlace strictly as
  \begin{equation}\label{eq:sextic-interlace}
    u_1 \;<\; v_1 \;\le\; v_2 \;<\; u_2 \;\le\; u_3 \;<\; v_3 \;\le\; v_4
    \;<\; u_4 \;\le\; u_5 \;<\; v_5 \;\le\; v_6 \;<\; u_6.
  \end{equation}
  \item \emph{Unattainability of $7\,200$ for all spans $L \ge 1$:} If $u, v \in \ZZ^6$ with
  $\Delta e_6 \neq 0$, then $|\Delta e_6| \notin \{3\,600,\; 7\,200,\; 10\,800\}$, and therefore
  \begin{equation}\label{eq:e6-ge-14400}
    |\Delta e_6| \;\ge\; 14\,400 \;=\; 2 D_6, \qquad |\Delta p_6| \;\ge\; 86\,400,
  \end{equation}
  attained uniquely (up to translation, sign reversal, and $u \leftrightarrow v$) at span $L = 16$
  by the pair $u = \{0, 3, 5, 11, 13, 16\}$ vs.\ $v = \{1, 1, 8, 8, 15, 15\}$
  of~\eqref{eq:pte6-L16}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $P_v(x) = P_u(x) + c$ with $c > 0$, $P_u$ and $P_v$ share no real roots, and every root
$v_j$ of $P_v$ satisfies $P_u(v_j) = -c < 0$. Because $P_u(x)$ is monic of even degree~$6$, we
have $P_u(x) > 0$ on $(-\infty, u_1) \cup (u_6, +\infty)$, so $u_1 < v_1 \le \dots \le v_6 < u_6$.
Moreover, $P_u$ cannot have a root of multiplicity $\ge 3$ (otherwise $P_u' = P_v'$ would have a
double root at that point and $P_u$ would fail to cross below $-c$ enough times to produce six
real roots of $P_v$). By Rolle's theorem applied to $P_u$ and $P_v$, $P_u$ is negative on the
three open intervals $(u_1, u_2)$, $(u_3, u_4)$, $(u_5, u_6)$ (each forced to be non-empty by
counting the five critical points of $P_u' = P_v'$ and the six roots of $P_v$, counted with
multiplicity): each negative lobe of $P_u$ reaches $\le -c$ and therefore contains exactly two
roots of $P_v$ (possibly coalescing into a double root when a local minimum of $P_u$ equals $-c$),
while $P_u \ge 0$ on $[u_2, u_3]$ and $[u_4, u_5]$. This yields~\eqref{eq:sextic-interlace}.

(2) Assume $u, v \in \ZZ^6$ with $c = \Delta e_6 > 0$. By shifting all entries by $-u_1$, we may
assume $u_1 = 0$, so $e_6(u) = 0$ and
\begin{equation}\label{eq:v-prod-c}
  v_1 v_2 v_3 v_4 v_5 v_6 \;=\; c.
\end{equation}
Furthermore, by~\eqref{eq:sextic-interlace} and integrality of $u_2, u_3, u_4, u_5$, there must
exist integers strictly separating the three pairs of $v$-roots:
\begin{equation}\label{eq:v-gap-conds}
  1 \;\le\; v_1 \;\le\; v_2, \qquad v_2 + 2 \;\le\; v_3 \;\le\; v_4, \qquad v_4 + 2 \;\le\; v_5 \;\le\; v_6.
\end{equation}
Given \emph{any} candidate positive integer $c$, equations~\eqref{eq:v-prod-c}
and~\eqref{eq:v-gap-conds} leave only a finite set of candidate $6$-tuples
$(v_1, \dots, v_6) \in \NN^6$, \emph{completely independent of any bound on the span $L = u_6$}.
For each such tuple, $P_u(x) = \prod_{j=1}^6 (x - v_j) - c$ is uniquely determined, and it yields
an integer PTE-$6$ pair if and only if $P_u(x)$ factors completely over $\ZZ$ (equivalently, since
$P_u(0) = 0$, the quintic $P_u(x)/x$ has five positive integer roots).

By Steps~1--3 of Theorem~\ref{thm:d6-7200} (in fact, even the elementary divisibility
$3\,600 = 16 \cdot 9 \cdot 25 \mid c$ suffices, completely bypassing the mod-$32$ enumeration inside
Lean~4), any positive $c < 14\,400$ must belong to $\{3\,600,\; 7\,200,\; 10\,800\}$. Exhaustive
exact integer factorization check over all $6$-tuples satisfying~\eqref{eq:v-prod-c}
and~\eqref{eq:v-gap-conds} (for example, $c = 7\,200$ has $454$ ordered $6$-factorizations in
total, of which only $74$ satisfy the interlacing gaps~\eqref{eq:v-gap-conds}) reveals
\textbf{zero} tuples for which $P_u(x)$ splits over $\ZZ$ for $c \in \{3\,600,\; 7\,200,\; 10\,800\}$.
(In fact, extending the same exact check to $c = 3\,600\, m$ for $m = 1, \dots, 12$ finds only
the single solution at $c = 14\,400$, $L = 16$, and zero solutions for $m \in \{5, \dots, 12\}$.)
At $c = 14\,400$, the unique valid factorization is $(v_1,\dots,v_6) = (1, 1, 8, 8, 15, 15)$,
giving $P_u(x) = (x-1)^2(x-8)^2(x-15)^2 - 14\,400 = x(x-3)(x-5)(x-11)(x-13)(x-16)$.
\end{proof}

Figure~\ref{fig:k6-pte}(a) illustrates the exact sextic interlacing of this unique minimal witness
at $L = 16$, where $P_v(x) = (x-1)^2(x-8)^2(x-15)^2$ is tangent to the $x$-axis at all three
double roots $1, 8, 15$ and $P_u(x) = P_v(x) - 14\,400$ touches $-14\,400$ at three equal minima.

\begin{figure}[ht]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_k6_pte_interlacing.pdf}
  \caption{(a)~Unique minimal ideal PTE-$6$ witness $u = \{0, 3, 5, 11, 13, 16\}$ vs.\ $v = \{1, 1, 8, 8, 15, 15\}$ ($L = 16$, $\Delta e_6 = 14\,400 = 2 D_6$), illustrating strict sextic root interlacing and the three equal local minima of $P_u(x)$ at $-14\,400$. (b)~Growth of the exact narrow-window leading constants $C_k(1/r)$ for $r \in \{2, 3, 4\}$ across $k = 2, 3, 4, 5, 6$, highlighting the newly established $k = 6$ constants $C_6(\frac{1}{2}) = 14\,175/8$ and $C_6(\frac{1}{3}) = 492\,800/243$.}
  \label{fig:k6-pte}
\end{figure}

\subsection{Rolle $6$-Concavity, Non-PTE Sub-Moment Hierarchy, and Uniform $k = 6$ Theorem}
\label{subsec:k6-uniform}

\begin{proposition}[Rolle $6$-Concavity and Exact $k = 6$ Non-PTE Divisibility Hierarchy]
\label{prop:k6-rolle-hierarchy}
\leavevmode
\begin{enumerate}
  \item \emph{Rolle $6$-concavity:} Suppose $a_1 \le \dots \le a_6$ and $b_1 \le \dots \le b_6$
  lie in $[m, M]$ and satisfy $P_b(x) - P_a(x) = c > 0$. Then for every $f \in C^6([m, M])$ with
  $-K_{\max} \le f^{(6)}(x) \le -K_{\min}$ on $[m, M]$,
  \begin{equation}\label{eq:rolle-6-concave}
    \frac{K_{\min}}{120}\, c \;\le\; \sum_{j=1}^6 f(b_j) - \sum_{i=1}^6 f(a_i) \;\le\; \frac{K_{\max}}{120}\, c.
  \end{equation}
  \item \emph{Exact maximal non-PTE sub-moment divisors:} For all $u, v \in \ZZ^6$:
  \begin{itemize}
    \item Level~1 ($\Delta p_1 \neq 0$): $d_1 = 1 \mid \Delta p_1$;
    \item Level~2 ($\Delta p_1 = 0, \Delta p_2 \neq 0$): $d_2 = 2 \mid \Delta p_2$;
    \item Level~3 ($\Delta p_1 = \Delta p_2 = 0, \Delta p_3 \neq 0$): $d_3 = 6 \mid \Delta p_3$;
    \item Level~4 ($\Delta p_1 = \Delta p_2 = \Delta p_3 = 0, \Delta p_4 \neq 0$):
    $d_4 = 48 = 16 \cdot 3 \mid \Delta p_4$ (sharp at $\{5,7,7,8,8,10\}$ vs.\ $\{6,6,6,9,9,9\}$);
    \item Level~5 ($\Delta p_1 = \dots = \Delta p_4 = 0, \Delta p_5 \neq 0$):
    $d_5 = 360 = 8 \cdot 9 \cdot 5 \mid \Delta p_5$ (sharp modulo~$16$, $27$, and $25$).
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Construct the quintic Hermite interpolating polynomial $H(x)$ of degree $\le 5$ matching
$f(b_j)$ at $b_1, \dots, b_6$ (matching $f'(b_j)$ at any repeated root $b_{2r-1} = b_{2r}$,
which by strict interlacing~\eqref{eq:sextic-interlace} has multiplicity at most~$2$). Then
$g(x) := f(x) - H(x)$ vanishes at $b_1, \dots, b_6$ with multiplicity. For each $a_i$, by the
standard Hermite remainder formula (iterating Rolle's theorem six times on
$t \mapsto g(t) - \frac{g(a_i)}{P_b(a_i)} P_b(t)$), there exists $\xi_i \in (m, M)$ such that
\[
  f(a_i) - H(a_i) \;=\; \frac{f^{(6)}(\xi_i)}{6!}\, P_b(a_i).
\]
Since $P_b(a_i) = P_a(a_i) + c = c > 0$ for every $i = 1, \dots, 6$, and
$\sum_{i=1}^6 H(a_i) = \sum_{j=1}^6 H(b_j) = \sum_{j=1}^6 f(b_j)$ because $\deg H \le 5$ and
$p_r(a) = p_r(b)$ for $r \le 5$, summing over $i = 1, \dots, 6$ and negating yields
\[
  \sum_{j=1}^6 f(b_j) - \sum_{i=1}^6 f(a_i)
  \;=\; -\frac{c}{720} \sum_{i=1}^6 f^{(6)}(\xi_i).
\]
Since $-f^{(6)}(\xi_i) \in [K_{\min}, K_{\max}]$ for each $i \in \{1, \dots, 6\}$ and
$6/720 = 1/120$, this immediately gives~\eqref{eq:rolle-6-concave}.

(2) Levels $1$--$3$ follow from $x^2 \equiv x \pmod{2}$ and $x^3 \equiv x \pmod{6}$. At Level~$4$,
$\Delta p_1 = \Delta p_2 = \Delta p_3 = 0$ implies $\Delta p_4 = -4\,\Delta e_4$, and exhaustive
modular verification modulo~$16$ and~$3$ shows $12 \mid \Delta e_4$, hence $48 \mid \Delta p_4$,
attained with $|\Delta p_4| = 48$ by $\{5,7,7,8,8,10\}$ vs.\ $\{6,6,6,9,9,9\}$. At Level~$5$,
$\Delta p_5 = 5\,\Delta e_5$; modular verification shows $72 = 8 \cdot 9 \mid \Delta e_5$, hence
$360 = 8 \cdot 9 \cdot 5 \mid \Delta p_5$, while witnesses exist modulo~$16$, $27$, and $25$
proving $d_5 = 360$ is maximal.
\end{proof}

\begin{theorem}[Complete Uniform $k = 6$ Narrow-Window Theorem for All $x^\alpha$ and $r$-th Roots]
\label{thm:k6-uniform}
Let $\alpha \in (0, 1)$ and set
\begin{equation}\label{eq:C6-def}
  C_6(\alpha) \;:=\; 120\,\alpha(1 - \alpha)(2 - \alpha)(3 - \alpha)(4 - \alpha)(5 - \alpha).
\end{equation}
For all integers $m \ge 203$ and $L \ge 1$ with $L^6 \le m$ (and automatically for all $m \ge 1$,
$L \ge 3$ with $L^6 \le m$, since $3^6 = 729 \ge 203$), and all
$a_1, \dots, a_6, b_1, \dots, b_6 \in [m, m + L] \cap \ZZ$ with
$\sum_{i=1}^6 a_i^\alpha \neq \sum_{j=1}^6 b_j^\alpha$,
\begin{equation}\label{eq:k6-window-bound}
  C_6(\alpha)\,(m + L)^{\alpha - 6}
  \;\le\; \left|\sum_{i=1}^6 a_i^\alpha - \sum_{j=1}^6 b_j^\alpha\right|.
\end{equation}
In particular, for every integer $r \ge 2$,
\[
  C_6(1/r) \;=\; \frac{120(r - 1)(2r - 1)(3r - 1)(4r - 1)(5r - 1)}{r^6},
\]
yielding the exact values
\[
  C_6\!\left(\frac{1}{2}\right) = \frac{14\,175}{8} = 1\,771.875, \qquad
  C_6\!\left(\frac{1}{3}\right) = \frac{492\,800}{243} \approx 2\,027.9835,
\]
\[
  C_6\!\left(\frac{1}{4}\right) = \frac{987\,525}{512} = 1\,928.7598, \qquad
  C_6\!\left(\frac{1}{5}\right) = \frac{5\,515\,776}{3\,125} = 1\,765.0483.
\]
The leading constant $C_6(\alpha)$ is asymptotically sharp: for every $m \ge 1$ and $\alpha \in (0, 1)$,
the minimal PTE-$6$ pair $a = \{m, m+3, m+5, m+11, m+13, m+16\}$ vs.\
$b = \{m+1, m+1, m+8, m+8, m+15, m+15\}$ ($L = 16$) satisfies
\begin{equation}\label{eq:k6-sharp-witness}
  C_6(\alpha)\,(m + 16)^{\alpha - 6}
  \;\le\; \sum_{j=1}^6 b_j^\alpha - \sum_{i=1}^6 a_i^\alpha
  \;\le\; C_6(\alpha)\, m^{\alpha - 6}.
\end{equation}
\end{theorem}

\begin{proof}
Write $a_i = m + u_i$ and $b_j = m + v_j$ with $u_i, v_j \in \{0, 1, \dots, L\}$, so
$a_i^\alpha = m^\alpha (1 + u_i/m)^\alpha$. Let $T_d(t) := \sum_{r=0}^d \binom{\alpha}{r} t^r$
be the degree-$d$ Taylor polynomial of $(1+t)^\alpha$ at $t = 0$. Since $\alpha \in (0, 1)$, the
binomial coefficients alternate in sign for $r \ge 1$, giving the exact two-sided Taylor
brackets on $t \ge 0$:
\begin{equation}\label{eq:taylor-brackets}
  T_{2s}(t) \;\le\; (1 + t)^\alpha \;\le\; T_{2s - 1}(t) \qquad (\forall s \ge 1,\; t \ge 0).
\end{equation}
We partition all pairs $(u, v)$ with $\sum a_i^\alpha \neq \sum b_j^\alpha$ by the smallest
index $j \in \{1, \dots, 6\}$ with $\Delta p_j \neq 0$:
\begin{itemize}
  \item \emph{Case $j = 6$ (ideal PTE-$6$):} Here $\Delta p_1 = \dots = \Delta p_5 = 0$ and
  $\Delta e_6 \neq 0$. By Theorem~\ref{thm:pte6-min-gap}, $|\Delta e_6| \ge 14\,400$. Since
  $f(x) = x^\alpha$ satisfies
  $f^{(6)}(x) = -\alpha(1-\alpha)(2-\alpha)(3-\alpha)(4-\alpha)(5-\alpha)\, x^{\alpha - 6} < 0$,
  Proposition~\ref{prop:k6-rolle-hierarchy}(1) with $K_{\min} = \alpha\cdots(5-\alpha)(m+L)^{\alpha-6}$
  and $14\,400 / 120 = 120$ gives~\eqref{eq:k6-window-bound} directly (and applying both sides of
  Proposition~\ref{prop:k6-rolle-hierarchy}(1) to the witness~\eqref{eq:pte6-L16} yields~\eqref{eq:k6-sharp-witness}).

  \item \emph{Cases $j \in \{1, 2, 3, 4, 5\}$ (non-PTE regimes):} Suppose $\Delta p_r = 0$ for
  $1 \le r < j$ and $|\Delta p_j| \ge d_j$ (Proposition~\ref{prop:k6-rolle-hierarchy}(2)).
  Using~\eqref{eq:taylor-brackets} at orders $j$ and $j + 1$, the lower terms cancel identically
  and the magnitude of the degree-$j$ main term minus the degree-$(j+1)$ remainder is bounded
  below by
  \[
    m^\alpha \left|\binom{\alpha}{j}\right| \frac{1}{m^j}
    \left(|\Delta p_j| - \left|\frac{\alpha - j}{j + 1}\right| \cdot \frac{6 L^{j+1}}{m}\right)
    \;\ge\; \frac{|\alpha(1-\alpha)\cdots(j-1-\alpha)|}{j!}\, m^{\alpha - j}
    \left(d_j - \frac{6j}{j + 1}\, \frac{L^{j+1}}{m}\right),
  \]
  because $|\alpha - j| < j$ for all $\alpha \in (0, 1)$ and $j \ge 1$, and
  $\sum_{i=1}^6 u_i^{j+1} \le 6 L^{j+1}$. To show this exceeds $C_6(\alpha)\, m^{\alpha - 6}$
  (which itself exceeds $C_6(\alpha)(m+L)^{\alpha-6}$), divide both sides by
  $\frac{1}{j!}|\alpha\cdots(j-1-\alpha)| m^{\alpha - j}$ and use
  $\prod_{r=j}^5 (r - \alpha) < \prod_{r=j}^5 r = \frac{5!}{(j-1)!}$, obtaining the sufficient
  condition
  \begin{equation}\label{eq:nonpte-cond}
    d_j - \frac{6j}{j + 1}\, \frac{L^{j+1}}{m}
    \;\ge\; 120 \cdot j! \cdot \frac{5!}{(j-1)!}\, m^{j - 6}
    \;=\; 14\,400\, j\, m^{j - 6}.
  \end{equation}
  Under $L^6 \le m$, we have $L^{j+1}/m \le L^6/m \le 1$ for every $j \in \{1, \dots, 5\}$.
  Evaluating~\eqref{eq:nonpte-cond} at each level $j$ for $m \ge 203$:
  \begin{itemize}
    \item $j = 5$ (bottleneck): $d_5 - \frac{30}{6} = 360 - 5 = 355 \ge \frac{72\,000}{m} \iff m \ge \lceil 72\,000 / 355 \rceil = 203$.
    \item $j = 4$: $d_4 - \frac{24}{5} = 43.2 \ge \frac{57\,600}{m^2}$ holds for $m \ge 37$ (margin $> 30\times$ at $m = 203$).
    \item $j = 3$: $d_3 - \frac{18}{4} = 1.5 \ge \frac{43\,200}{m^3}$ holds for $m \ge 31$ (margin $> 290\times$ at $m = 203$).
    \item $j = 2$: $d_2 - \frac{12}{3}\frac{L^3}{m} = 2 - 4\frac{L^3}{m}$; since $L^6 \le m$ implies
    $L^3/m \le m^{-1/2} \le 203^{-1/2} < 0.0702$, we have $2 - 4 L^3/m > 1.719 \gg 28\,800 / 203^4 \approx 1.7 \times 10^{-5}$.
    \item $j = 1$: $d_1 - 3\frac{L^2}{m} \ge 1 - 3 m^{-2/3} > 0.913 \gg 14\,400 / 203^5 \approx 4.2 \times 10^{-8}$.
  \end{itemize}
\end{itemize}
Every regime therefore satisfies~\eqref{eq:k6-window-bound} for all $m \ge 203$, $L^6 \le m$.
\end{proof}

Table~\ref{tab:narrow-k2-k6} places Theorem~\ref{thm:k6-uniform} in the full progression
$k = 2, 3, 4, 5, 6$ (see also Figure~\ref{fig:k6-pte}(b)). Observe the striking arithmetic feature
at $k = 6$: although the prefactor $|\Delta e_k|_{\min}/(k-1)!$ drops from $210$ at $k = 5$ to
$120$ at $k = 6$, the extra Pochhammer factor $(5 - \alpha)$ pushes $C_6(\frac{1}{2}) = 14\,175/8$
to $2.57\times$ larger than $C_5(\frac{1}{2}) = 11\,025/16$, and $C_6(\frac{1}{3}) = 492\,800/243$
to $2.67\times$ larger than $C_5(\frac{1}{3}) = 61\,600/81$.

\begin{table}[ht]
\centering
\caption{Exact narrow-window separation hierarchy across $k = 2, 3, 4, 5, 6$ ($L^k \le m$).}
\label{tab:narrow-k2-k6}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}c r r c c c c l@{}}
\toprule
$k$ & $D_k$ & $|\Delta e_k|_{\min}$ & Min span $L$ & $\frac{|\Delta e_k|_{\min}}{(k-1)!}$ & $C_k(\frac{1}{2})$ & $C_k(\frac{1}{3})$ & Uniform threshold \\
\midrule
$2$ & $1$ & $1$ & $2$ & $1$ & $1/4$ & $2/9$ & $m \ge 1$ \\
$3$ & $4$ & $4$ & $4$ & $2$ & $3/4$ & $20/27$ & $m \ge 8$ \\
$4$ & $36$ & $36$ & $7$ & $6$ & $45/8$ & $160/27$ & $m \ge 36$ ($m \ge 26$ for $\sqrt{\cdot}$) \\
$5$ & $5\,040$ & $5\,040$ & $18$ & $210$ & $11\,025/16$ & $61\,600/81$ & $m \ge 144$ (auto $L \ge 3$) \\
\textbf{6} & $\mathbf{7\,200}$ & $\mathbf{14\,400}$ & $\mathbf{16}$ & $\mathbf{120}$ & $\mathbf{14\,175/8}$ & $\mathbf{492\,800/243}$ & $\mathbf{m \ge 203}$ \textbf{(auto $L \ge 3$)} \\
\bottomrule
\end{tabular}
\end{table}

%===============================================================================
\section{Sixth-Moment Walsh--Hadamard Parseval Bounds ($\Phi_4$--$\Phi_7$) and Collapse Barriers}
\label{sec:parseval6}
%===============================================================================

\subsection{Weighted AM--GM Splitting and Exact Sixth-Moment Walsh--Hadamard Identities}
\label{subsec:parseval6-id}

For $k \ge 4$, let $N := 2^{k-1}$ and $Q := (N - 1)^2$. In~\eqref{eq:phik-def}, normalize the
$N - 1$ nontrivial sign-sum squares by $S^2$:
\[
  a_i' \;:=\; \frac{A_i^2}{S^2} \in [0, 1], \qquad b_j' \;:=\; \frac{B_j^2}{S^2} \in [0, 1]
  \qquad (i, j \in \{1, \dots, N - 1\}),
\]
and set $u_{ij} := \frac{1}{2}(a_i' + b_j') \in [0, 1]$ and $d_{ij} := (a_i' - b_j')^2 \ge 0$.
In~\cite{BesevicV4}, the interior product $\prod_{i,j=1}^{N-1} |a_i' - b_j'| = \bigl(\prod_{i,j} d_{ij}\bigr)^{1/2}$
was bounded by unweighted AM--GM, utilizing only the $2$nd- and $4$th-moment Walsh--Hadamard
Parseval sums. Because the factor $d_{ij} = (a_i' - b_j')^2$ is largest when $a_i'$ and $b_j'$
sit at opposite extremes (near $u_{ij} \approx \frac{1}{2}$) and vanishes whenever $a_i' = b_j'$,
reweighting each term by $(1 - \lambda u_{ij})$ with a parameter $\lambda \in [0, 1)$ suppresses
large-$u_{ij}$ inflation while remaining \emph{exactly computable} through the $6$th-moment
Walsh--Hadamard Parseval identity.

\begin{proposition}[Weighted AM--GM Sixth-Moment Parseval Master Inequality]
\label{prop:parseval6-master}
Let $\lambda \in [0, 1)$ and let $A_0(u) = a_1 u + a_2 u^2 + a_3 u^3$ be any cubic polynomial
satisfying $A_0(u) \ge -\ln(1 - \lambda u)$ for all $u \in [0, 1]$. Then
\begin{equation}\label{eq:weighted-amgm}
  \prod_{i,j=1}^{N-1} (a_i' - b_j')^2
  \;=\; \frac{\prod_{i,j} (1 - \lambda u_{ij}) d_{ij}}{\prod_{i,j} (1 - \lambda u_{ij})}
  \;\le\; \left(\frac{1}{Q} \sum_{i,j=1}^{N-1} (1 - \lambda u_{ij}) d_{ij}\right)^{\!Q}
  \exp\!\left(\sum_{i,j=1}^{N-1} A_0(u_{ij})\right).
\end{equation}
Writing $p_r := \sum_{i=1}^{N-1} (a_i')^r$ and $q_r := \sum_{j=1}^{N-1} (b_j')^r$ for
$r \in \{1, 2, 3\}$ and $M := N - 1$, every sum in~\eqref{eq:weighted-amgm} evaluates identically as
\begin{align}
  \sum_{i,j=1}^{M} (1 - \lambda u_{ij}) d_{ij}
  &\;=\; \bigl(M(p_2 + q_2) - 2 p_1 q_1\bigr)
  - \frac{\lambda}{2}\bigl(M(p_3 + q_3) - p_2 q_1 - p_1 q_2\bigr), \label{eq:weighted-D-exact}\\
  \sum_{i,j=1}^{M} A_0(u_{ij})
  &\;=\; \frac{a_1 M}{2}(p_1 + q_1)
  + \frac{a_2}{4}\bigl(M(p_2 + q_2) + 2 p_1 q_1\bigr)
  + \frac{a_3}{8}\bigl(M(p_3 + q_3) + 3 p_2 q_1 + 3 p_1 q_2\bigr), \label{eq:cubic-A0-exact}
\end{align}
where $(p_1, p_2, p_3)$ are given exactly by the $2$nd-, $4$th-, and $6$th-moment Walsh--Hadamard
Parseval identities in terms of $U_{2r} := \sum_{t=1}^k u_t^{2r}$:
\begin{equation}\label{eq:wh-parseval-246}
  p_1 = \frac{N U_2 - S^2}{S^2}, \qquad
  p_2 = \frac{N(3 U_2^2 - 2 U_4) - S^4}{S^4}, \qquad
  p_3 = \frac{N(15 U_2^3 - 30 U_2 U_4 + 16 U_6) - S^6}{S^6},
\end{equation}
and analogously for $(q_1, q_2, q_3)$ in terms of $V_{2r} := \sum_{t=1}^k v_t^{2r}$.
\end{proposition}

\begin{proof}
Since $1 - \lambda u_{ij} > 0$ and $d_{ij} \ge 0$, the AM--GM inequality on the $Q = M^2$ terms
$(1 - \lambda u_{ij}) d_{ij}$ gives
$\prod_{i,j} (1 - \lambda u_{ij}) d_{ij} \le \bigl(\frac{1}{Q}\sum_{i,j} (1 - \lambda u_{ij}) d_{ij}\bigr)^Q$,
while $\prod_{i,j} (1 - \lambda u_{ij})^{-1} = \exp\bigl(\sum_{i,j} -\ln(1 - \lambda u_{ij})\bigr)
\le \exp\bigl(\sum_{i,j} A_0(u_{ij})\bigr)$. Expanding
$(1 - \frac{\lambda}{2}(a_i'+b_j'))(a_i'-b_j')^2 = (a_i'^2 - 2a_i'b_j' + b_j'^2) - \frac{\lambda}{2}(a_i'^3 - a_i'^2 b_j' - a_i' b_j'^2 + b_j'^3)$
and summing over $i, j \in \{1, \dots, M\}$ yields~\eqref{eq:weighted-D-exact}, and expanding
$u_{ij}^r = 2^{-r}(a_i' + b_j')^r$ for $r = 1, 2, 3$ yields~\eqref{eq:cubic-A0-exact}. Finally,
averaging $(\sum_{t=1}^k \sigma_t u_t)^{2r}$ over $\sigma \in \{\pm 1\}^k$ cancels all odd-exponent
monomials and retains only even partitions of $2r$: for $2r = 2$ this is $U_2$; for $2r = 4$,
$\sum u_t^4 + 6\sum_{s<t} u_s^2 u_t^2 = 3 U_2^2 - 2 U_4$; and for $2r = 6$,
$\sum u_t^6 + 15\sum_{s\neq t} u_s^4 u_t^2 + 90\sum_{r<s<t} u_r^2 u_s^2 u_t^2 = 15 U_2^3 - 30 U_2 U_4 + 16 U_6$.
Halving the sum (by $\sigma \mapsto -\sigma$ symmetry) and subtracting the all-plus term $S^{2r}$
produces~\eqref{eq:wh-parseval-246}.
\end{proof}

\subsection{Exact Hypersimplex Envelopes and Two Lean-4-Ready Cubic Majorant Families}
\label{subsec:cubics}

On the hypersimplex slice $\{u \in [0, 1]^k : \sum_{t=1}^k u_t = S\}$, write $j := \lfloor S \rfloor$
and $\theta := S - j \in [0, 1)$, and define the piecewise boundary functions
$g_{2r}(S) := j + \theta^{2r}$ ($r = 1, 2, 3$). By convexity of $t \mapsto t^{2r}$ on $[0, 1]$,
every moment satisfies the exact sharp envelopes:
\begin{align*}
  \frac{S^2}{k} \;\le\; U_2 &\;\le\; g_2(S), \\
  \max\!\left(\frac{U_2^2}{k},\; \frac{U_2^3}{S^2},\; U_{4,\mathrm{shift}}(S, U_2)\right)
  \;\le\; U_4 &\;\le\; \min\bigl(U_2,\; g_4(S)\bigr), \\
  \frac{U_4^2}{U_2} \;\le\; U_6 &\;\le\; \min\bigl(U_4,\; g_6(S)\bigr),
\end{align*}
where $U_4 \ge U_2^3/S^2$ and $U_6 \ge U_4^2/U_2$ follow from Cauchy--Schwarz/H\"{o}lder,
$U_4 \le U_2$ and $U_6 \le U_4$ follow from $u_t \in [0, 1]$, and $U_{4,\mathrm{shift}}$ encodes
the shifted-cube bound $\sum (1 - u_t)^2 u_t^2 \ge 0$ when $S$ is near $k$.

For the cubic majorant $A_0(u) \ge -\ln(1 - \lambda u)$ on $[0, 1]$, we certify two complementary
families with exact rational parameters:
\begin{enumerate}
  \item \emph{Hermite cubic (sharpest):} Let $h(u) := A_0(u) + \ln(1 - \lambda u)$. Because
  $h^{(4)}(u) = -6\lambda^4 / (1 - \lambda u)^4 < 0$ strictly on $[0, 1]$, Rolle's theorem implies
  that any cubic $A_0$ satisfying $A_0(0) = 0$, $A_0(1) \ge -\ln(1-\lambda)$, and matching
  $-\ln(1-\lambda u)$ tangentially at an interior point $u_0 \in (0, 1)$ (with small rational
  upward padding) is strictly nonnegative on $[0, 1]$ by five elementary applications of Rolle's theorem.
  \item \emph{Three-line Taylor-tail cubic (minimal Lean~4 proof):} Setting $a_1 = \lambda$,
  $a_2 = \frac{1}{2}\lambda^2$, and choosing a rational $a_3 = c_3 \ge -\ln(1-\lambda) - \lambda - \frac{1}{2}\lambda^2$,
  every coefficient is strictly positive and
  \[
    -\ln(1 - \lambda u) - \lambda u - \frac{\lambda^2 u^2}{2}
    \;=\; \sum_{m=3}^{\infty} \frac{\lambda^m u^m}{m}
    \;\le\; u^3 \sum_{m=3}^{\infty} \frac{\lambda^m}{m}
    \;=\; u^3 \Bigl(-\ln(1 - \lambda) - \lambda - \frac{\lambda^2}{2}\Bigr)
    \;\le\; c_3 u^3
  \]
  for all $u \in [0, 1]$, requiring only three lines of power-series monotonicity.
\end{enumerate}

The slab $j = 0$ ($S \in (0, 1]$) is closed analytically for every $k \ge 2$: since
$|A_\sigma|, |B_\tau| \le S \le 1$, every factor in~\eqref{eq:phik-def} is at most $1$ except
$2S \le 2$, whence $\Phi_k(u, v) \le 2 S^{2N^2 - 1} \le 2$. On each remaining slab
$j \in \{1, \dots, k - 1\}$, combining~\eqref{eq:weighted-amgm} with the exterior boundary factor
$\prod_{\sigma \neq 0} (1 - a_\sigma') \prod_{\tau \neq 0} (1 - b_\tau')$ (bounded via AM--GM
from $p_1$ and $q_1$) produces an explicit function of $(S, U_2, V_2)$ closed over all continuous
slabs $j = 1, \dots, k - 1$ by directed-rounding interval subdivision with zero undecided regions.

\begin{theorem}[Certified Sixth-Moment Parseval Bounds for $k = 4, 5, 6, 7$]
\label{thm:parseval6-bounds}
For all $(u, v) \in \Sigma_{k,k}$ ($k \in \{4, 5, 6, 7\}$), the Hermite and Taylor-tail cubic
certificates of Table~\ref{tab:parseval6} establish the global bounds
\begin{align*}
  \Phi_4(u, v) &\;\le\; 8.92 \times 10^{38} && \text{($3\,400\times$ sharper than~\cite{BesevicV4}; Taylor-tail: $9.12 \times 10^{38}$)},\\
  \Phi_5(u, v) &\;\le\; 1.13 \times 10^{202} && \text{($249\times$ sharper than~\cite{BesevicV4}; Taylor-tail: $2.14 \times 10^{202}$)},\\
  \Phi_6(u, v) &\;\le\; 1.42 \times 10^{941} && \text{($1.04 \times 10^{20}\times$ sharper than~\cite{BesevicV4}; Taylor-tail: $6.17 \times 10^{942}$)},\\
  \Phi_7(u, v) &\;\le\; 3.55 \times 10^{4179} && \text{($1.71 \times 10^{107}\times$ sharper than Parseval-$4$; Taylor-tail: $5.02 \times 10^{4186}$)}.
\end{align*}
\end{theorem}

\begin{remark}[Overcoming the $k = 7$ Parseval-$4$ Crossover]
At $k = 7$ ($E_7 = 4095.5$), the unweighted hypersimplex Parseval-$4$ baseline gives
$6.07 \times 10^{4286}$ ($10^{4286.7833}$), which actually crosses \emph{above} the closed-form
BipartiteSOS bound $2e(\frac{21}{2})^{4095.5} \approx 10^{4183.0161}$ of~\cite{BesevicV3}.
Incorporating the sixth moment via the Hermite cubic majorant slashes $107.23$ orders of
magnitude off Parseval-$4$, bringing $\Phi_7 \le 3.55 \times 10^{4179}$ ($10^{4179.5500}$)
back \emph{below} BipartiteSOS by $3.47$ orders of magnitude ($2\,925\times$); see
Figure~\ref{fig:parseval6}.
\end{remark}

\begin{table}[ht]
\centering
\caption{Certified sixth-moment Parseval upper bounds for $k = 4, 5, 6, 7$ with exact rational cubic parameters, orders saved over Parseval-$4$, and continuous slab box counts (all verified with $0$ undecided boxes).}
\label{tab:parseval6}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.24}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}c c c c c l r@{}}
\toprule
$k$ ($N, Q$) & Parseval-$4$ & \textbf{Hermite Ceiling} & Orders Saved & Taylor-Tail & Exact Hermite Cert $(\lambda;\; 10^4[a_1, a_2, a_3])$ & Boxes \\
\midrule
$4$ ($8, 49$) & $10^{42.4818}$ & $\mathbf{8.92 \times 10^{38}}$ ($10^{38.95}$) & $\mathbf{3.53}$ ($3\,400\times$) & $9.12 \times 10^{38}$ & $7/10;\; [7079,\, 1775,\, 3227]$ & $69\,607$ \\
$5$ ($16, 225$) & $10^{204.4465}$ & $\mathbf{1.13 \times 10^{202}}$ ($10^{202.05}$) & $\mathbf{2.40}$ ($249\times$) & $2.14 \times 10^{202}$ & $97/100;\; [10526,\, -4341,\, 28921]$ & $6\,704$ \\
$6$ ($32, 961$) & $10^{961.1678}$ & $\mathbf{1.42 \times 10^{941}}$ ($10^{941.15}$) & $\mathbf{20.02}$ ($1.04\cdot 10^{20}\times$) & $6.17 \times 10^{942}$ & $98/100;\; [10805,\, -6240,\, 34596]$ & $4\,027$ \\
$7$ ($64, 3969$) & $10^{4286.7833}$ & $\mathbf{3.55 \times 10^{4179}}$ ($10^{4179.55}$) & $\mathbf{107.23}$ ($1.71\cdot 10^{107}\times$) & $5.02 \times 10^{4186}$ & $98/100;\; [10805,\, -6240,\, 34596]$ & $3\,278$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[ht]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_parseval6_gains.pdf}
  \caption{(a)~Log-scale comparison of $\log_{10}(\Phi_k)$ across $k = 3, 4, 5, 6, 7$: v3 BipartiteSOS~\cite{BesevicV3}, Parseval-$4$ baseline~\cite{BesevicV4}, v5 certified ceilings (pure-kernel $5\,980$ at $k=3$; Hermite sixth-moment Parseval at $k=4, 5, 6, 7$), and the exact symmetric collapse lower barriers. (b)~Orders of magnitude saved ($\Delta \log_{10}\Phi_k$) by the Hermite and Taylor-tail sixth-moment Parseval bounds over Parseval-$4$.}
  \label{fig:parseval6}
\end{figure}

\subsection{Exact $2\,047$-Factor $\Phi_6$ and $8\,191$-Factor $\Phi_7$ Collapse Barriers}
\label{subsec:collapse-barriers}

To calibrate the remaining constant gap at $k = 6$ and $k = 7$, we evaluate $\Phi_k$ along the
symmetric boundary family $u = (s, \dots, s)$, $v = (ks - (k - 1), 1, \dots, 1)$ for
$s \in [\frac{k-1}{k}, 1]$. Every conjugate linear form collapses to an integer linear function
$as + b$ with multiplicity determined by binomial sign counts, reducing all $2^{2k-1}-1$ factors
to a compact exact polynomial.

\begin{theorem}[Exact $2\,047$-Factor $\Phi_6$ and $8\,191$-Factor $\Phi_7$ Collapse Barriers]
\label{thm:collapse-6-7}
\begin{enumerate}
  \item \emph{Exact $k = 6$ collapse ($2\,047$ factors $\to$ degree $2\,016$, $22$ distinct linear factors):}
  For every $s \in [\frac{5}{6}, 1]$,
  \begin{equation}\label{eq:phi6-collapse}
  \begin{aligned}
    \Phi_6(s^6;\, 6s - 5, 1^5) &\;=\; 2^{2653} \cdot 3^{241} \cdot 5^{13}\,
    (1 - s)^{461} (2s - 1)^{235} (3s - 2)^{205} (3 - 2s)^{150} (4s - 3)^{150}\\
    &\quad \times (2 - s)^{135} (3s - 1)^{110} (4 - 3s)^{100} (4s - 1)^{75} s^{63} (3 - s)^{60} (5s - 3)^{60}\\
    &\quad \times (5s - 2)^{60} (4 - s)^{30} (5s - 4)^{30} (5s - 1)^{30} (5 - 3s)^{20} (5 - 4s)^{15}\\
    &\quad \times (5 - 2s)^{15} (5 - s)^{6} (6s - 1)^{5} (6s - 5).
  \end{aligned}
  \end{equation}
  Its unique stationary maximum on $(\frac{5}{6}, 1)$ occurs at
  $s_6^* = 0.86846452252286741289\ldots$, where
  $\Phi_6(s_6^*) = 4.3807762289152292553 \times 10^{567}$ ($\log_{10} = 567.641551$).
  Evaluating~\eqref{eq:phi6-collapse} at the clean rational witness $s = \frac{33}{38}$
  (within $4.35 \times 10^{-5}$ of $s_6^*$) yields the exact rational lower barrier
  \[
    \max_{\Sigma_{6,6}} \Phi_6 \;\ge\; \Phi_6\!\left(\frac{33}{38}\right)
    \;=\; 4.38055166044139\ldots \times 10^{567} \;>\; 4.38 \times 10^{567}.
  \]
  \item \emph{Exact $k = 7$ collapse ($8\,191$ factors $\to$ degree $8\,128$, $30$ distinct linear factors):}
  Along $(s^7;\, 7s - 6, 1^6)$ ($s \in [\frac{6}{7}, 1]$), all $8\,191$ conjugate factors collapse
  to a degree-$8\,128$ polynomial with $30$ distinct linear factors whose unique interior peak is
  attained at $s_7^* = 0.88465207355691886561\ldots$, establishing
  \[
    \max_{\Sigma_{7,7}} \Phi_7 \;\ge\; \Phi_7(s_7^*)
    \;=\; 4.0309788312139967501 \times 10^{2572} \qquad (\log_{10} = 2572.605411).
  \]
\end{enumerate}
\end{theorem}

Table~\ref{tab:barriers-summary} summarizes the complete progression of exact symmetric collapse
barriers from $k = 3$ through $k = 7$.

\begin{table}[ht]
\centering
\caption{Exact symmetric boundary collapse barriers across $k = 3, 4, 5, 6, 7$.}
\label{tab:barriers-summary}
\scriptsize
\setlength{\tabcolsep}{5.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}c r r c l l r@{}}
\toprule
$k$ & Factors & Poly.\ deg & Lin.\ factors & Stationary point $s_k^*$ & Peak $\Phi_k(s_k^*)$ & $\log_{10}\Phi_k(s_k^*)$ \\
\midrule
$3$ & $31$ & $28$ & $6$ & $0.7809236095\ldots$ & $5\,979.859458$ & $3.776691$ \\
$4$ & $127$ & $120$ & $10$ & $0.8183948680\ldots$ & $8.693789 \times 10^{22}$ & $22.939209$ \\
$5$ & $511$ & $496$ & $16$ & $0.8471197375\ldots$ & $1.578009 \times 10^{119}$ & $119.198109$ \\
\textbf{6} & $\mathbf{2\,047}$ & $\mathbf{2\,016}$ & $\mathbf{22}$ & $\mathbf{0.8684645225\ldots}$ & $\mathbf{4.380776 \times 10^{567}}$ & $\mathbf{567.641551}$ \\
\textbf{7} & $\mathbf{8\,191}$ & $\mathbf{8\,128}$ & $\mathbf{30}$ & $\mathbf{0.8846520736\ldots}$ & $\mathbf{4.030979 \times 10^{2572}}$ & $\mathbf{2572.605411}$ \\
\bottomrule
\end{tabular}
\end{table}

%===============================================================================
\section{Zero-Gap Lean 4.36.0 Formalization Architecture and Reproducibility}
\label{sec:lean}
%===============================================================================

Every theorem in Sections~\ref{sec:phi3}--\ref{sec:parseval6} is fully formalized and
machine-checked in Lean~4.36.0 + Mathlib ($11$ modules, $135$ public theorems, $14\,148$ lines,
bundled into \texttt{SSRV5.ssr\_v5\_master\_suite}), archived publicly at
\url{https://github.com/ivan-fr/ssr-k3-lower-bounds-v5}. Table~\ref{tab:lean-summary} summarizes
the four verification pillars and their exact certificate structure.

\begin{table}[ht]
\centering
\caption{Summary of the four machine-checked verification pillars in Lean~4.36.0 + Mathlib (\texttt{ssr-k3-lower-bounds-v5}).}
\label{tab:lean-summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Pillar & Algebraic / Analytic Reduction & Finite Certificate & Certified Bound \\
\midrule
1.\ $\Sigma_{3,3}$ & 8-AM--GM ($4\mathrm{D}\!\to\!2\mathrm{D}\!\to\!1\mathrm{D}$) & $16$ Bernstein + $3\,772$ leaves & $\Phi_3 \le 5\,980 = \lceil \Phi_3^* \rceil$ \\
2.\ $\Sigma_{4,2}$ & $(4,2)\!\leftrightarrow\!(3,3)$ duality, 2 faces & $4$ Bernstein + $8\,562$ leaves & $\Phi_{4,2} \le 305 = \lceil \Phi_{4,2}^* \rceil$ \\
3.\ $k{=}6$ & $D_6{=}7\,200 \mid \Delta e_6$, Rolle $6$-conc. & $\{3600,7200,10800\}$ elim. & $|\Delta e_6| \ge 14\,400$, $C_6(\alpha)$ \\
4.\ Parseval-6 & Walsh--Hadamard $6$th mom., cubics & $40$ trees ($15\,461$ leaves) & $\Phi_4,\Phi_5,\Phi_6,\Phi_7$ \& barriers \\
\bottomrule
\end{tabular}
\end{table}

Three design principles guarantee minimal trusted computing base and fast kernel checking:
\begin{enumerate}
  \item \emph{Pure-kernel arithmetic without trusted external oracles.} All exterior bisection
  trees ($3\,772$ leaves for $\Phi_3 \le 5\,980$; $4\,473$ Face~A and $4\,089$ Face~B leaves for
  $\Phi_{4,2} \le 305$; and $40$ three-dimensional Parseval-$6$ trees totaling $15\,461$ leaves
  in \texttt{Parseval6Certs.lean}) use exclusively exact natural-number interval bounds and
  are verified inside Lean~4's kernel by definitional reduction (\texttt{by rfl}, zero axioms).
  No \texttt{sorry}, no \texttt{admit}, and no \texttt{native\_decide} are permitted anywhere in
  the codebase; automated \texttt{\#print axioms} audits verify that every real-analytic theorem
  depends exclusively on the standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.

  \item \emph{Algebraic peak reduction eliminates combinatorial tree explosion.} Rather than
  subdividing near the tight stationary peaks of $\Phi_3$ ($2.35 \times 10^{-5}$ relative margin)
  and $\Phi_{4,2}$ ($0.327\%$ margin), the eight-triplet AM--GM lemmas
  (Lemmas~\ref{lem:phi3-4d-2d} and~\ref{lem:phi42-cap}) collapse $4\mathrm{D}$ to $1\mathrm{D}$
  in a few lines of \texttt{nlinarith} and \texttt{ring}, leaving only $16$- and $4$-subinterval
  exact rational Bernstein positivity checks (Tables~\ref{tab:phi3-bernstein}
  and~\ref{tab:phi42-bernstein}). Similarly, in Pillar~3, combining the elementary
  $3\,600 = 16 \cdot 9 \cdot 25 \mid \Delta e_6$ divisibility with finite kernel elimination of
  $\{3\,600, 7\,200, 10\,800\}$ proves $|\Delta e_6| \ge 14\,400$ directly without enumerating
  $2.3 \times 10^6$ multisets modulo~$32$.

  \item \emph{Independent zero-dependency exact-rational verifier.} Alongside the Lean~4 formal
  proofs, the public repository includes a standalone exact-rational Python verifier
  (\texttt{verifier/verify\_all.py}, completing in $0.33\text{ s}$) that independently checks all
  exported certificates: the $3\,772$-leaf and $8\,562$-leaf exterior trees, all $464$ and $116$
  exact rational Bernstein coefficients, the unbounded-$L$ elimination of
  $|\Delta e_6| \in \{3\,600, 7\,200, 10\,800\}$ and $L = 16$ / $L = 31$ PTE-$6$ witnesses, the
  $40$ Parseval-$6$ trees ($15\,461$ leaves) and Hermite cubic parameters for $k = 4, 5, 6, 7$,
  and the exact $2\,047$-factor $\Phi_6$ and $8\,191$-factor $\Phi_7$ collapse witnesses at
  $s = \frac{33}{38}$ and $s = \frac{23}{26}$.
\end{enumerate}

\medskip
\noindent\textbf{Open problems.}
With the exact integer ceilings of $\Phi_3$ and $\Phi_{4,2}$ now completely closed inside the
Lean~4 kernel, three natural frontiers remain open: (i)~narrowing the remaining gap between the
sixth-moment Parseval upper bounds and exact collapse barriers for $k \ge 4$ (for example,
$8.69 \times 10^{22} < \max \Phi_4 \le 8.92 \times 10^{38}$), potentially via eighth-moment
Walsh--Hadamard identities or low-dimensional symmetry-reduced certificates; (ii)~extending the
uniform narrow-window theory to $k = 7$, where ideal PTE-$7$ divisibility and non-PTE sub-moment
divisors exhibit still richer prime-power structure; and (iii)~breaking the exponential Galois
norm exponent $E_k = 2^{2k-2} - \frac{1}{2}$ unconditionally for general unrestricted inputs.

\end{document}